\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\numberwithin{equation}{section}

\newcommand{\rev}{eb2131f9ea36494a32b81f67a8f3e22d05564ddc794731dcaecf0cd91d54bfaf}

\newcommand{\lettered}[1]{\addtocounter{theorem}{-1}\renewcommand{\thetheorem}{#1}%
  \renewcommand{\theHtheorem}{main.#1}}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\tm}{\mathbin{\dot{-}}}
\newcommand{\card}[1]{\lvert #1\rvert}

\newcommand{\Zv}[1]{Z_{#1}}
\newcommand{\NP}[2]{N_{#1}(#2)}
\newcommand{\IP}[2]{I_{#1}(#2)}
\newcommand{\HP}[3]{H_{#1,#2}(#3)}
\newcommand{\BP}[2]{B(#1,#2)}
\newcommand{\JP}[2]{J_{#1}(#2)}
\newcommand{\PP}[2]{P(#1,#2)}
\newcommand{\DP}[2]{D(#1,#2)}

\newcommand{\ctr}[2]{#1_0#2}
\newcommand{\lt}[1]{[#1]}
\newcommand{\fsg}[3]{f_{#1}(#2,#3)}
\newcommand{\hf}[2]{\mathcal H_{#1}(#2)}
\newcommand{\Ap}[1]{A^{\langle #1\rangle}}
\newcommand{\uz}[1]{#1^{+}}
\newcommand{\soc}[1]{\operatorname{Soc}(#1)}
\newcommand{\Mul}[1]{M_{#1}}
\newcommand{\Rq}[1]{R_{#1}}
\newcommand{\Chain}[2]{C_{#1,#2}}
\newcommand{\ce}[2]{e_{#1,#2}}

\DeclareMathOperator{\rk}{rank}

\DeclareMathOperator{\chr}{char}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\supp}{supp}

\title{Nonvanishing power maps on nilpotent algebras and contracted semigroup algebras}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Nonvanishing power maps on nilpotent algebras and contracted semigroup algebras}

\hypersetup{
  pdftitle={Nonvanishing power maps on nilpotent algebras and contracted semigroup algebras},
  pdfauthor={Yifeng Li},
  pdfsubject={Let A be a finite-dimensional nilpotent commutative associative algebra over an algebraically closed field F. We prove that n dim V <= dim A whenever the n-th power of every nonzero element of a subspace V of A is nonzero, for all n >= 1 in characteristic zero and for n = p\textasciicircum a m with a >= 0 and 1 <= m < p in characteristic p. For n = p\textasciicircum a with a >= 1 we characterise the fields of characteristic p over which this subspace inequality holds: they are the fields on which t -> t\textasciicircum p is surjective. In contrast, the analogous bound for a subspace consisting entirely of actual n-th powers fails for every n >= 2 in characteristic zero. For a finite-dimensional nilpotent commutative associative algebra A over a field F of characteristic p, m = p\textasciicircum a and n = p\textasciicircum(a+b) j with a, b >= 0 and 1 <= j < p, we prove n dim U <= dim A for every subspace U of A in which every nonzero element is r\textasciicircum m for some r in A with r\textasciicircum n != 0, provided F is algebraically closed, or j = 1 and either b = 0 or t -> t\textasciicircum p is surjective. We also classify the exponents n >= 1 for which injective nonvanishing n-th powers on a subset of a commutative semigroup with zero imply nonvanishing n-th powers on its linear span in the contracted semigroup algebra over a field. These are 1 and the prime powers in characteristic zero, and the powers of p, including 1, in characteristic p. The results are formalised in Lean 4.},
  pdfkeywords={nilpotent algebras, Eggert's conjecture, power maps, contracted semigroup algebras, Frobenius map, formal verification}
}

\DeclareUrlCommand\versionhash{\urlstyle{rm}}
\DeclareFieldFormat{version}{\bibstring{version}\space\versionhash{#1}}
\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
Let $A$ be a finite-dimensional nilpotent commutative associative algebra over an algebraically
closed field $F$. We prove that $n\dim V\le\dim A$ whenever the $n$-th power of every nonzero
element of a subspace $V$ of $A$ is nonzero, for all $n\ge1$ in characteristic zero and for
$n=p^am$ with $a\ge0$ and $1\le m<p$ in characteristic $p$. For $n=p^a$ with $a\ge1$ we
characterise the fields of characteristic $p$ over which this subspace inequality holds: they are
the fields on which $t\mapsto t^p$ is surjective. In contrast, the analogous bound for a subspace
consisting entirely of actual $n$-th powers fails for every $n\ge2$ in characteristic zero. For a
finite-dimensional nilpotent commutative associative algebra $A$ over a field $F$ of characteristic
$p$, $m=p^a$ and $n=p^{a+b}j$ with $a,b\ge0$ and $1\le j<p$, we prove $n\dim U\le\dim A$ for every
subspace $U$ of $A$ in which every nonzero element is $r^m$ for some $r\in A$ with $r^n\ne0$,
provided $F$ is algebraically closed, or $j=1$ and either $b=0$ or $t\mapsto t^p$ is surjective. We also
classify the exponents $n\ge1$ for which injective nonvanishing $n$-th powers on a subset of a
commutative semigroup with zero imply nonvanishing $n$-th powers on its linear span in the
contracted semigroup algebra over a field. These are $1$ and the prime powers in characteristic
zero, and the powers of $p$, including $1$, in characteristic $p$. The results are formalised in
Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}

Let $A$ be a finite-dimensional vector space over a field $F$ with a commutative associative
nilpotent product, $V\subseteq A$ a subspace and $n\ge1$ with $v^n\ne0$ for
every nonzero $v\in V$, the condition $\NP nV$ of \cref{sec:conventions}. On $d$ chains
$x_k,\dots,x_k^n$ with vanishing products across chains and in length $n+1$, the products $x_k^j$
with $1\le k\le d$ and $1\le j\le n$ form a basis of $A$, and $(\sum_kc_kx_k)^j=\sum_kc_k^jx_k^j$;
so the span $V$ of the $x_k$ has $\NP nV$ and $\dim A=n\dim V$ (\cref{sec:chains},
\cref{cor:sharp}). For associative algebras over algebraically closed fields, Bergman
\cite[Lemma~3, p.~3]{Bergman2014} (page references to arXiv v2) proves $\dim V^i\ge\dim V$ for
$1\le i\le n$, $V^i$ being spanned by the products of $i$ elements of $V$; as the $V^i$ may overlap,
these bounds do not add up. Eggert \cite[conjecture~(C), p.~632]{Eggert1971} conjectured, for
finite commutative nilpotent algebras $J$ over the field with $p$ elements, that
$\dim J^{(i-1)}\ge p\dim J^{(i)}$, where $J^{(i)}$ is the subalgebra of $p^i$-th powers of elements
of $J$ (his notation, p.~631); Bergman's Conjecture~1 \cite[p.~1]{Bergman2014} is the form
$\dim A\ge p\dim A^{(p)}$ over perfect fields of characteristic $p$, $A^{(p)}$ being the image of the
$p$-th power map. As relatives of it Bergman poses Questions~15 to 19 \cite[pp.~6--8]{Bergman2014}.
Question~16 asks whether $\BP Fn$ (\cref{sec:conventions}) holds for algebraically closed $F$, that
is, whether the bound $n\dim V\le\dim A$ holds at the source of the power map $v\mapsto v^n$;
Questions~17 and 18 ask about its image and about prescribed roots, and Question~15 about spans in
contracted semigroup algebras.

\begingroup\lettered{A}
\begin{theorem}\label{thm:A}
\leavevmode
\begin{enumerate}[label=(\arabic*)]
\item Let $F$ be an algebraically closed field and $n\ge1$. If $\chr F=0$, or if $\chr F=p$ is a
prime and $n=p^am$ with $a,m\in\N$ and $1\le m<p$, then $\BP Fn$ holds.
\item Let $F$ be an algebraically closed field, $n\ge1$, $A$ a finite-dimensional $F$-vector space
with an associative product satisfying $\Zv{n+1}$, and $V\subseteq A$ a subspace with $\NP nV$. Then
$n\dim V\le\dim A$.
\item Let $p$ be a prime, $F$ a field of characteristic $p$ and $a\ge1$. Then $\BP F{p^a}$ holds if
and only if $t\mapsto t^p$ is a surjection $F\to F$.
\item Let $F$ be a field and $n\ge2$, and suppose that some $c\in F$ is not of the form $t^n$ with
$t\in F$. Then there are a commutative associative product on $A=F^{2n-1}$ satisfying $\Zv{n+1}$ and
a subspace $V\subseteq A$ with $\dim V=2$, $\NP nV$ and $\dim A<n\dim V$.
\end{enumerate}
\end{theorem}
\endgroup

Part~(1) answers Question~16 affirmatively in characteristic zero and in characteristic $p$ for
$n=p^am$ with $m<p$. Part~(2) answers the noncommutative variant of Question~16 raised in
Question~19 \cite[p.~8]{Bergman2014} under the additional hypothesis $\Zv{n+1}$, and parts~(3)
and~(4) concern the field variants of Question~19; by part~(4), $\BP Fn$ with $n\ge2$ forces
$t\mapsto t^n$ to be onto $F$ (\cref{cor:fieldobstruction}). Bergman \cite[p.~11]{Bergman2014}
notes that Korbel\'a\v r \cite{Korbelar2010} ends with a generalisation of Eggert's conjecture
equivalent to the case $n=p$ of Question~16 over fields of characteristic $p$ that are not assumed
perfect.

Asgharzadeh and Mahdavi show that over algebraically closed fields of characteristic $p$ the bound
$p\dim V\le\dim A$ under $\NP pV$ for all algebras is equivalent to Eggert's inequality for all
algebras \cite[Proposition~2.4, p.~4]{AsgharzadehMahdaviLocal}. They also prove, in any
characteristic, $n\dim V\le\dim A$ under $\NP nV$ for every $n\ge1$ when $A$ is a subalgebra of a
finite product of algebras $t_jL_j[t_j]/(t_j^{c_j})$ with field extensions $L_j/F$
\cite[Corollary~5.29, p.~42]{AsgharzadehMahdaviLocal}. Theorem~A(1) restricts the exponent and not
the algebra. For $q=p^a$ in characteristic $p$ the power map $v\mapsto v^q$ is additive
(\eqref{eq:frobenius} in \cref{sec:fields-frobenius}), and \cref{lem:spanbound} rests on this.

At the image of the power map, Question~17 \cite[p.~7]{Bergman2014} asks, over an algebraically
closed field, whether the dimension inequality holds when every element of the target subspace $W$
is an actual $n$-th power in $A$, the condition $\IP nW$. For $q=p^a$ with $a\in\N$ it holds over
every field $F$ of characteristic $p$, for every finite-dimensional $F$-vector space $A$ with a
commutative associative nilpotent product: a subspace $W$ with $\IP qW$ lies in the span $\Rq q$ of
the $q$-th powers (\cref{sec:fields-frobenius}), so $q\dim W\le q\dim\Rq q\le\dim A$ by
\cref{lem:spanbound}.

\begingroup\lettered{B}
\begin{theorem}\label{thm:B}
\leavevmode
\begin{enumerate}[label=(\arabic*)]
\item Let $F$ be an algebraically closed field with $2_F\ne0$. Then there are a commutative
associative product on $A=F^7$ satisfying $\Zv4$ and a subspace $W\subseteq A$ with $\dim W=4$,
$\IP2W$ and $\dim A<2\dim W$.
\item Let $F$ be an algebraically closed field and $n\ge3$ with $n_F\ne0$. Then there are a
commutative associative product on $A=F^{3n-1}$ satisfying $\Zv{n+2}$ and a subspace $W\subseteq A$
with $\dim W=3$, $\IP nW$ and $\dim A<n\dim W$.
\end{enumerate}
\end{theorem}
\endgroup

Thus over every algebraically closed field of characteristic zero and for every $n\ge2$, the bound
holds at the source and fails at the image of $v\mapsto v^n$ (end of the proof of \cref{thm:B} in
\cref{sec:images-three}).

Taking $k$ copies of these algebras with the componentwise product gives, for every algebraically
closed $F$ and every $k\in\N$: if $2_F\ne0$, a commutative associative product on $A=F^{7k}$
satisfying $\Zv4$ and a subspace $W\subseteq A$ with $\IP2W$ and $2\dim W=\dim A+k$; and if $n\ge3$
and $n_F\ne0$, a commutative associative product on $A=F^{k(3n-1)}$ satisfying $\Zv{n+2}$ and a
subspace $W\subseteq A$ with $\IP nW$ and $n\dim W=\dim A+k$.

Between source and image lie prescribed roots. Question~18 \cite[p.~7]{Bergman2014} asks, for a
finite-dimensional nilpotent commutative algebra $A$ over an algebraically closed field and
$1\le m\le n$, whether $n\dim U\le\dim A$ when every nonzero $u\in U$ has a root $r\in A$ with
$r^m=u$ and $r^n\ne0$, written $\HP mnU$.

\begingroup\lettered{C}
\begin{theorem}\label{thm:D}
\leavevmode
\begin{enumerate}[label=(\arabic*)]
\item Let $p$ be a prime, $F$ a field of characteristic $p$ and $a,b,j\in\N$ with $1\le j<p$, and put
$m=p^a$ and $n=p^a(p^bj)$. Suppose that $F$ is algebraically closed, or that $j=1$ and either $b=0$
or $t\mapsto t^p$ is a surjection $F\to F$. Then every finite-dimensional $F$-vector space $A$ with a
commutative associative nilpotent product and every subspace $U\subseteq A$ with $\HP mnU$ satisfy
$n\dim U\le\dim A$.
\item Let $F$ be an algebraically closed field with $2_F\ne0$. Then there are a commutative
associative product on $A=F^7$ satisfying $\Zv4$ and subspaces $W,U\subseteq A$ with $\dim W=4$,
$\IP2W$, $U\subseteq W$, $\dim U=3$, $\HP23U$ and $\dim A<3\dim U$.
\end{enumerate}
\end{theorem}
\endgroup

Part~(1) follows from Theorem~A, applied to the span $\Rq m$ with its restricted product, and
\cref{lem:spanbound}; part~(2) contains Theorem~B(1): one
algebra on $F^7$ carries $W$ with $7<2\cdot4$ and $U\subseteq W$ with $7<3\cdot3$; a smaller earlier
example at $(m,n)=(2,3)$ is recalled in \cref{sec:images-seven}.

In the contracted semigroup algebra $\ctr FS$ of a commutative semigroup $S$ with zero, with
$\lt0=0$, Question~15 \cite[p.~6]{Bergman2014} asks whether for $\chr F=0$, finite $X\subseteq S$ and
$\JP nX$ every nonzero element of the span of the $\lt x$, $x\in X$, has nonzero $n$-th power. The
property $\PP Fn$ of \cref{def:contracted} allows arbitrary $X$, an equivalent form by
\cref{cor:finitetests} below; $\DP nd$ is a counterexample with $d$ letters and signs that works
over every nontrivial ring.

\begingroup\lettered{D}
\begin{theorem}\label{thm:C}
\leavevmode
\begin{enumerate}[label=(\arabic*)]
\item Let $F$ be a field of characteristic zero and $n\ge1$. Then $\PP Fn$ holds if and only if
$n=1$ or $n$ is a prime power.
\item For every $n>1$ that is not a prime power, $\DP n{2n}$ holds.
\item Let $p$ be a prime, $F$ a field of characteristic $p$ and $n\ge1$. Then $\PP Fn$ holds if and
only if $n=p^a$ for some $a\in\N$. Moreover, if $n$ is not of this form, there are a finite
commutative semigroup with zero $S$ satisfying $\Zv{n+1}$ and a finite set $X\subseteq S$ with
$\card X=2p-1$, $0\notin X$ and $\JP nX$ such that $f=\sum_{x\in X}\lt x\in\ctr FS$ satisfies $f\ne0$
and $f^n=0$.
\item $\DP64$ holds.
\item Let $F$ be a field of characteristic zero, $S$ a commutative semigroup with zero, $X\subseteq S$
a finite set and $\epsilon\colon S\to\Z$ with $0\notin X$, $\JP6X$ and $\epsilon(x)\in\{1,-1\}$ for
every $x\in X$. If $\fsg FX\epsilon\ne0$ and $\fsg FX\epsilon^6=0$ in $\ctr FS$, then $\card X\ge4$.
\end{enumerate}
\end{theorem}
\endgroup

Part~(1) answers Question~15 for every $n$ and every field of characteristic zero, and part~(3) is
its analogue in characteristic $p$. By the classification, finite tests suffice.

\begin{corollary}\label{cor:finitetests}
Let $F$ be a field and $n>0$. Let $P_{\mathrm{fin}}(F,n)$ be the condition $\PP Fn$ for finite $X$
only, and let $P_{\mathrm{nil}}(F,n)$ be that condition for finite $S$ satisfying $\Zv{n+1}$ and
finite $X$ with $0\notin X$ only. Then $\PP Fn\iff P_{\mathrm{fin}}(F,n)$ and
$\PP Fn\iff P_{\mathrm{nil}}(F,n)$.
\end{corollary}

\Cref{cor:finitetests} is proved in \cref{sec:words-finite}.

Counterexamples to Question~15 were known. The Omega Institute formally verifies one at $n=6$ with
three letters and coefficients $1,\zeta,\zeta^2$ over $\mathbb C$, $\zeta$ a primitive cube root of
unity \cite[theorem \texttt{result}, lines 336--515]{Omega15}, three-letter examples for all
positive multiples of $6$ over fields containing such a root
\cite[theorem \texttt{root\_witness}, lines 235--259 of \texttt{BergmanCyclicCoefficients.lean}, and
theorem \texttt{terminal\_powers}, lines 200--202 of \texttt{BergmanCyclicSemigroup.lean}]{OmegaCyclic},
and two-letter examples with coefficients $\pm1$ over every field for $n\ge2$ whenever
$\sum_{j\in I}(-1)^j\binom nj=0$ for a finite $I\subseteq\N$ with $0\in I$, $n\notin I$
\cite[theorem \texttt{partition\_family}, lines 531--565]{OmegaPartition}. Ma and Zhang
\cite[Theorem~1, p.~2, Corollaries~3 and~5, pp.~3--4]{MaZhang2026} give the multiples of $6$ in
characteristic zero with a primitive cube root of unity and a two-letter example at $n=35$ over
every field of characteristic zero; the proof of their Corollary~5 \cite[pp.~4--5]{MaZhang2026}
gives the two-letter construction for every $n\ge2$ and every such alternating partition.
Theorem~D decides $\PP Fn$ for all $n\ge1$ and all fields, with signed examples for every $n>1$
that is not a prime power. At $n=6$, over fields of characteristic zero, four letters are the least
with coefficients $\pm1$ (\cref{cor:signedminimum}), whereas over fields containing a primitive cube
root of unity $\zeta$ the three-letter examples above with coefficients $1,\zeta,\zeta^2$ suffice.

Three arguments carry the proofs. The first is an induction for Theorem~A(1). The generic
multiplication, the count of layers with one exceptional last layer, the quotient by the
annihilator of $u^p$ and the removal of a subspace of the socle of that quotient are in the proof of Asgharzadeh and
Mahdavi \cite[Lemmas~1.3--1.4, p.~2, and the proof of Theorem~1.1, pp.~3--4]{AsgharzadehMahdaviFormula},
for the exponent $p$. We keep a generic multiplication $\Mul u$ and work with cones where Frobenius gives subspaces.
In $Q=A/\ker\Mul{u^n}$ we compare the maximum dimensions of subspaces avoiding respectively the
cones $y^n=0$ and $y^n\in J$ ($y\in Q$), where $J=\theta^{-1}(\soc A)$ for the
injective map $\theta\colon Q\to A$ induced by $\Mul{u^n}$; two different lifts of intersections of
$V$ with subspaces of $A$ relate $\dim V$ to these two maxima. Maximal avoiding subspaces
(\cref{sec:cones}) and kernels moved along lines of multipliers (\cref{sec:motion}) give two
estimates that charge the last layer differently, and their sum with weights $n-1$ and $1$ closes an
induction on $\dim A$ (\cref{sec:layers}). This core argument, applied to the exponent $m$ of
$n=p^am$, needs only that $1,\dots,m-1$ are nonzero in $F$, which holds for $m<p$, and the factor
$p^a$ is then removed in $\Rq{p^a}$ (\cref{sec:fields}). The second consists of explicit
constructions of spaces of actual powers for Theorem~B: a seven-dimensional algebra of squares,
which also carries the root space of Theorem~C(2) (\cref{sec:images-seven}), and for $n\ge3$ a
quotient of three chains in which a parameter argument produces the roots
(\cref{sec:images-three}). The third is a bounded binomial cancellation for Theorem~D. The mixed
words $x^{n-i}y^i$ of $(\epsilon(x)\lt x+\epsilon(y)\lt y)^n$ with $\epsilon(y)=-\epsilon(x)$ carry
$(-1)^i\binom ni$ times the pure coefficient, and a semigroup identifying words of degree $n$ only
within one class per pure power kills the power once each class cancels. For $n$ not a prime power an alternating identity
among the $\binom ni$ with multiplicities below $n$, and below $\lfloor n/2\rfloor$ in the middle
degree, yields disjoint classes (\cref{sec:words}); the converse reaches the Frobenius case through a
valuation ring in which $p$ is not a unit (\cref{sec:spans}).

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batch \href{https://github.com/clareLab/math/tree/\rev/batches/B0166}{\texttt{B0166}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where Theorem~A is \texttt{R0413}, Theorem~B is
\texttt{R0414}, Theorem~C is \texttt{R0415} and Theorem~D is \texttt{R0416}, and in the Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0056/lean}{\texttt{papers/P0056/lean}} of
\cite{li2026math}. \Cref{app:lean} lists the declarations of every numbered statement.

\section{Products, powers and the equality example}\label{sec:defs}

\subsection{Conventions}\label{sec:conventions}

The natural numbers $\N$ contain $0$, and $a\tm b=\max(a-b,0)$. Rings are commutative with $1$. For
a field $F$ and $d\in\N$, $F^d$ is the space of functions $\{0,\dots,d-1\}\to F$ with pointwise
operations, $n_F=n\cdot1_F$, and $\chr F$ is the characteristic. For a module $M$ over a ring $R$,
$\dim_RM$, or $\dim M$, is the rank of $M$ as a natural number (Mathlib's \texttt{Module.finrank});
over a field it is the dimension of a finite-dimensional space and $0$ for an
infinite-dimensional one. A prime power is $\ell^b$ with $\ell$ prime and $b\ge1$, whereas $p^a$ with
$a\ge0$ includes $p^0=1$. The fields, rings, vector spaces and semigroups over which the conditions
below, \cref{def:contracted} and the theorems quantify range over one fixed universe of sets
(Lean's \texttt{Type}).

Let $A$ be a set with a binary operation, written $(x,y)\mapsto xy$. For $k\ge1$ and
$x_1,\dots,x_{k-1},z\in A$, the \emph{product of length $k$} of these entries is the right fold
$x_1(x_2(\cdots(x_{k-1}z)\cdots))$, equal to $z$ for $k=1$. For $n\in\N$ and $x\in A$, the
\emph{positive power} $x^n$ is the product of length $\max(n,1)$ all of whose entries are $x$; thus
$x^0=x^1=x$ and $x^{n+1}=x\,x^n$ for $n\ge1$. If $A$ has an element $0$, then $\Zv k$ means that
$k\ge1$ and every product of length $k$ equals $0$, and the operation is \emph{nilpotent} if $\Zv k$
holds for some $k$. For a ring $R$ and an $R$-module $A$, a \emph{product} on $A$ is an $R$-bilinear
map $A\times A\to A$, $(x,y)\mapsto xy$; no unit is assumed. It is \emph{associative} if
$(xy)z=x(yz)$, and \emph{commutative associative} if moreover $xy=yx$, for all $x,y,z\in A$. The
convention $x^0=x$ applies to positive powers only. Powers of scalars, polynomials, endomorphisms
and elements of a unital ring such as $\uz A$ below have their usual meaning, with zeroth power $1$.

For submodules $V,W,U\subseteq A$ and $m,n\in\N$, $\NP nV$ means that $v^n\ne0$ for every nonzero
$v\in V$; $\IP nW$ means that every $w\in W$ equals $r^n$ for some $r\in A$; and $\HP mnU$ means
that for every nonzero $w\in U$ there is $r\in A$ with $r^m=w$ and $r^n\ne0$. For a field $F$ and
$n\in\N$, $\BP Fn$ means: for every finite-dimensional $F$-vector space $A$, every commutative
associative nilpotent product on $A$ and every subspace $V\subseteq A$ with $\NP nV$, one has
$n\dim V\le\dim A$.

For a commutative associative product on $A$, the \emph{unitisation} $\uz A=R\oplus A$ with
$(a,x)(b,y)=(ab,ay+bx+xy)$ is a commutative ring, and $x\mapsto(0,x)$ is an injective $R$-linear
map with $(0,xy)=(0,x)(0,y)$ and $(0,x)^n=(0,x^n)$ for $n\ge1$.

\subsection{Truncated chains and the equality example}\label{sec:chains}

For a field $F$ and $d,n\in\N$ let $\Chain dn$ be the $F$-vector space with basis $\ce kj$, $k<d$,
$1\le j\le n$, and the product given on basis vectors by $\ce ki\ce kj=\ce k{i+j}$ if $i+j\le n$, all
other products of basis vectors being $0$: a direct sum of $d$ copies of $tF[t]/(t^{n+1})$, with
$\ce kj$ standing for $t^j$ in the copy $k$.

\begin{corollary}\label{cor:sharp}
For every field $F$ and all $n,d\ge1$ there are a commutative associative product on $A=F^{nd}$
satisfying $\Zv{n+1}$ and a subspace $V\subseteq A$ with $\dim V=d$ and $\NP nV$. In particular
$n\dim V=\dim A$.
\end{corollary}

\begin{proof}
On basis vectors $\ce ki,\ce{k'}j,\ce{k''}l$ both associations equal $\ce k{i+j+l}$ if $k=k'=k''$ and
$i+j+l\le n$, and $0$ otherwise, so the product of $\Chain dn$ is commutative associative; degrees
add in nonzero products of basis vectors, so it satisfies $\Zv{n+1}$, and $\dim\Chain dn=dn$. Let
$V_0$ be the span of the $d$ vectors $\ce k1$. For $1\le m<n$ one has $\ce k1\ce km=\ce k{m+1}$ and
$\ce l1\ce km=0$ for $l\ne k$, so induction on $m$ gives
$(\sum_kc_k\ce k1)^m=\sum_kc_k^m\ce km$ for $1\le m\le n$. At $m=n$ a nonzero $c_k$ gives the
nonzero coefficient $c_k^n$ at $\ce kn$, so $\NP n{V_0}$. Transport of the product along a linear
equivalence $\Chain dn\to F^{nd}$ keeps commutative associativity and $\Zv{n+1}$, and carries $V_0$
to a $d$-dimensional subspace $V$ with $\NP nV$; finally $\dim F^{nd}=nd$.
\end{proof}

\begin{corollary}\label{cor:rootsharp}
Let $F$ be an algebraically closed field, $m,n,d\in\N$ and $1\le m\le n$. Then there are a
commutative associative product on $A=F^{nd}$ satisfying $\Zv{n+1}$ and $g_k\in A$, $k<d$, such
that the span $U$ of the $g_k^m$ has $\dim U=d$ and $\HP mnU$. In particular
$n\dim U=\dim A$.
\end{corollary}

\begin{proof}
We work in $\Chain dn$ with $g_k=\ce k1$ and transport as in the proof of \cref{cor:sharp}.
There $g_k^m=\ce km$, so $\dim U=d$. A nonzero $u=\sum_kc_k\ce km$ has the root $r=\sum_ks_k\ce k1$ with
$s_k^m=c_k$, since $r^m=\sum_ks_k^m\ce km=u$, and $r^n=\sum_ks_k^n\ce kn\ne0$ as some $c_k$, hence
$s_k$, is nonzero.
\end{proof}

\section{Counting dimensions by avoiding cones}\label{sec:cones}


\begin{definition}\label{def:cone}
Let $F$ be a field, $E,B$ vector spaces over $F$ and $d\in\N$, and let $\hf dE$ be the $F$-span of
the functions $x\mapsto\ell_1(x)\cdots\ell_d(x)$ on $E$ with $\ell_1,\dots,\ell_d$ linear forms on
$E$ (the constant $1$ for $d=0$). A map $G\colon E\to B$ is a \emph{homogeneous polynomial map of
degree $d$} if $\ell\circ G\in\hf dE$ for every linear form $\ell$ on $B$, and $X\subseteq E$ is a
\emph{cone} if it is the common zero set of finitely many functions $\varphi_i\in\hf{d_i}E$,
$d_i\in\N$.
\end{definition}

Algebraically closed fields are infinite, so a polynomial vanishing on $F^N$ is $0$. Checking on the
spanning products shows: $\varphi(cx)=c^d\varphi(x)$ for $\varphi\in\hf dE$, so a homogeneous
polynomial map $G$ of degree $d$ has $G(cx)=c^dG(x)$ and cones are stable under scaling; linear maps
are homogeneous polynomial maps of degree $1$ and the zero map is one of every degree; composition on
either side with linear maps, and sums, preserve this property; in the coordinates of a basis of a
finite-dimensional $E$, each $\varphi\in\hf dE$ is a homogeneous polynomial of degree $d$; for
finite-dimensional $B$, a subspace $W\subseteq B$ and a homogeneous polynomial map $G\colon E\to B$,
the set $\{x:G(x)\in W\}$ is a cone; products of cones are cones; and on a finite-dimensional space
with a product, $x\mapsto x^n$ is a homogeneous polynomial map of degree $n$ for $n\ge1$, by the
expansion in the proof of \cref{lem:powertest}.

\begin{lemma}\label{lem:dependence}
Let $F$ be algebraically closed, $N,r\in\N$, and let $\mathcal E\subseteq F[X_0,\dots,X_{N-1}]$ be
a finite set of polynomials, each homogeneous of some degree, with common zero set
$Z\subseteq F^N$. Let $f_1,\dots,f_r\in F[X_0,\dots,X_{N-1}]$ be homogeneous of degrees
$d_1,\dots,d_r\ge1$ such that every $x\in Z$ with $f_1(x)=\dots=f_r(x)=0$ is $0$. Then for all
$h_0,\dots,h_r\in F[X_0,\dots,X_{N-1}]$ there is a nonzero $P\in F[Y_0,\dots,Y_r]$ with
$P(h_0(x),\dots,h_r(x))=0$ for every $x\in Z$.
\end{lemma}

\begin{proof}
The common zero set of the ideal generated by $\mathcal E$ and the $f_j$ lies in $\{0\}$, so the
Nullstellensatz and a comparison of homogeneous components give $M\ge1$ with $M\ge d_j$ for every
$j$ and polynomials $g_{ij}$ of degree at most $M-d_j$ with $X_i^M=\sum_jg_{ij}f_j$ on $Z$ for every
$i$. Rewriting monomials with these relations bounds the dimension of the span of the restrictions
to $Z$ of the polynomials of degree at most $t$ by $M^N(t+1)^r$, which for $t$ proportional to $s$
grows more slowly than the number $(s+1)^{r+1}$ of products $h_0^{\kappa_0}\cdots h_r^{\kappa_r}$
with all $\kappa_k\le s$; so for large $s$ these products are linearly dependent on $Z$, and a
dependence gives $P$.
\end{proof}

Bergman \cite[Lemma~3, p.~3]{Bergman2014} proves, for an associative algebra over an algebraically
closed field, an integer $n\ge1$ and a finite-dimensional subspace $V$ whose nonzero elements have
nonzero $n$-th powers, that $\dim V^i\ge\dim V$ for $1\le i\le n$, where $V^i$ is the span of the
products of $i$ elements of $V$; the following lemma is the form of his argument used here.

\begin{lemma}\label{lem:powertest}
Let $F$ be algebraically closed, $A$ an $F$-vector space with a product, $V\subseteq A$ a
finite-dimensional subspace, $m\in\N$, $W$ a finite-dimensional $F$-vector space and
$L\colon A\to W$ linear such that $v\in V$ and $L(v^{m+1})=0$ imply $v=0$. Then $\dim V\le\dim W$.
\end{lemma}

\begin{proof}
For a basis $b_0,\dots,b_{d-1}$ of $V$ and a word $w\colon\{0,\dots,m\}\to\{0,\dots,d-1\}$ put
$b_w=b_{w(0)}(b_{w(1)}(\cdots b_{w(m)}))$; stripping the first letter, induction on $m$ gives
\[
\Bigl(\sum_ky_kb_k\Bigr)^{m+1}=\sum_wy_{w(0)}\cdots y_{w(m)}\,b_w .
\]
With $L$ and coordinates on $W$ this gives $r=\dim W$ forms of degree $m+1$ in $y$ whose only common
zero in $F^d$ is $0$. If $d>r$, \cref{lem:dependence} with $\mathcal E=\emptyset$, these forms and
$h_k=X_k$ for $k\le r$ gives $P\ne0$ vanishing on $F^{r+1}$, as points of $F^{r+1}$ extend by
zeros; but then $P=0$.
\end{proof}

\subsection{Bounded length}\label{sec:cones-short}

For a product on $A$ and $i\ge1$, $\Ap i$ denotes the span of all products of length $i$; thus
$\Ap1=A$ and $v^i\in\Ap i$.

\begin{proof}[Proof of \cref{thm:A}(2)]
Taking $x_iz$ as one final entry shows $\Ap{i+1}\subseteq\Ap i$ for $i\ge1$, and $\Ap{n+1}=0$. By
associativity $(x_1(\cdots(x_kz)))y=x_1(\cdots(x_k(zy)))$, so for $1\le i<n$ we have
$v^n=v^{n-i}v^i$ and $v^{n-i}\Ap{i+1}=0$, as $v^{n-i}y$ is a product of length $n+1$ for $y$ a
product of length $i+1$. Hence, for $1\le i\le n$, $v\in V$ and $v^i\in\Ap{i+1}$ give $v^n=0$ and
$v=0$. \Cref{lem:powertest}, with $m=i-1$ and a linear extension $L$ of
$\Ap i\to\Ap i/\Ap{i+1}$, gives $\dim V+\dim\Ap{i+1}\le\dim\Ap i$; summing over $1\le i\le n$ gives
$n\dim V\le\dim A$.
\end{proof}

\subsection{Subspaces avoiding a cone}

Without a bound on the length of products, \cref{sec:layers} compares two forbidden sets: subspaces
whose nonzero vectors avoid a cone, and spaces covered, up to a subspace, by a homogeneous
polynomial map on a cone.

\begin{lemma}\label{lem:comparison}
Let $F$ be algebraically closed.
\begin{enumerate}[label=(\roman*),wide]
\item Let $E,B,C$ be finite-dimensional $F$-vector spaces, $X\subseteq E$ a cone, $U\subseteq E$,
$W\subseteq B$ and $K\subseteq C_0\subseteq C$ subspaces, $G\colon E\to B$ a homogeneous polynomial
map of degree $d\ge1$ and $H\colon E\to C$ one of degree $e\in\N$. Assume that every $x\in X\cap U$
with $G(x)\in W$ is $0$, and that for every $c\in C_0$ there is $x\in X$ with $c-H(x)\in K$. Then
\[
\dim C_0+\dim U+\dim W\le\dim K+\dim E+\dim B .
\]
\item Let $E,B$ be $F$-vector spaces with $B$ finite-dimensional, $X\subseteq E$ with $0\in X$ and
$cx\in X$ for $x\in X$, $c\in F$, and $G\colon E\to B$ with $G(cx)=c^dG(x)$ for all $c,x$, where
$d\ge1$. Let $K\subseteq W\subseteq B$ be subspaces such that every $x\in X$ with $G(x)\in K$ is
$0$. Then there is a subspace $K'$ with $K\subseteq K'\subseteq W$ such that every $x\in X$ with
$G(x)\in K'$ is $0$ and for every $w\in W$ there is $x\in X$ with $w-G(x)\in K'$.
\item Let $E$ be finite-dimensional, $X\subseteq E$ a cone with $0\in X$ and $V\subseteq E$ a
subspace with $X\cap V\subseteq\{0\}$. Then there is a subspace $V'\supseteq V$ with
$X\cap V'\subseteq\{0\}$ such that for every $w\in E$ there is $x\in X$ with $w-x\in V'$, and
$\dim U\le\dim V'$ for every subspace $U\subseteq E$ with $X\cap U\subseteq\{0\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $r=\dim E/U+\dim B/W$; it suffices to show $\dim C_0/K\le r$. In the coordinates of a basis
of $E$, $X$ is the common zero set $Z$ of finitely many homogeneous polynomials. Quotient
coordinates modulo a subspace (the quotient map followed by the coordinates of a basis of the
quotient) are linear and surjective with that kernel. Those of $x$ modulo $U$ and of $G(x)$ modulo
$W$ are $r$ forms of degrees $1$ or $d$, whose common zeros in $Z$ are the $x\in X\cap U$ with
$G(x)\in W$, hence $0$. Extend the quotient coordinates $\pi_0$ of $C_0$ modulo $K$ linearly to
$\pi$ on $C$; the coordinates of $\pi(H(x))$ are polynomials $p_0,p_1,\dots$. If $\dim C_0/K>r$,
\cref{lem:dependence} with these forms and $p_0,\dots,p_r$ gives $P\ne0$ with
$P(p_0(x),\dots,p_r(x))=0$ on $X$. But for $y\in F^{r+1}$, extended by zeros to $t$, there are
$c\in C_0$ with $\pi_0(c)=t$ and $x\in X$ with $c-H(x)\in K$, and $\pi(H(x))=t$ as $\pi_0(K)=0$; so
$P(y)=0$, and $P=0$, a contradiction.

(ii) Induction on $\dim W-\dim K$. If $K$ itself has the covering property, take $K'=K$.
Otherwise choose $w\in W$ with $w-G(x)\notin K$ for all $x\in X$; as $G(0)=0$ (take $c=0$), $x=0$
gives $w\notin K$, so $K_2=K+Fw\subseteq W$ has $\dim K_2>\dim K$. Let $x\in X$ with $G(x)=k+aw$,
$k\in K$. If $a=0$, then $x=0$. If $a\ne0$, choose $c$ with $c^d=a^{-1}$; then $cx\in X$ and
$w-G(cx)=-a^{-1}k\in K$, contrary to the choice of $w$. So $K_2$ satisfies the hypothesis on $K$,
and its $K'$, by induction, serves for $K$.

(iii) A cone is stable under scaling, so (ii) with $B=W=E$, $G=\mathrm{id}$, $d=1$ and $K=V$ gives
$V'\supseteq V$ with $X\cap V'\subseteq\{0\}$ and $E=X+V'$. For $U$ with $X\cap U\subseteq\{0\}$,
(i) with this $U$, the zero map $E\to E$ of degree $1$ as $G$, $W=B=E$, $H=\mathrm{id}$,
$C=C_0=E$ and $K=V'$ gives $\dim E+\dim U+\dim E\le\dim V'+\dim E+\dim E$.
\end{proof}

\subsection{Generic multipliers}

\Cref{prop:cost} needs $u$ such that each $x\mapsto u^{n-i}x^i$ vanishes on $V$ only at $0$.

\begin{proposition}\label{prop:multipliers}
Let $F$ be algebraically closed, $A$ an $F$-vector space with an associative product,
$V\subseteq A$ a finite-dimensional subspace and $n\ge2$ with $\NP nV$. Let $\mathcal U$ be the set
of $u\in V$ with $u^{n-i}x^i\ne0$ for all $i$ with $1\le i<n$ and all nonzero $x\in V$. Then
$\mathcal U$ is nonempty; $\mathcal U$ is \emph{Zariski open}, that is, there are $d\in\N$ and a
linear isomorphism $\beta\colon V\to F^d$ such that for every $u\in\mathcal U$ there is
$q\in F[X_0,\dots,X_{d-1}]$ with $q(\beta(u))\ne0$ and $z\in\mathcal U$ for every $z\in V$ with
$q(\beta(z))\ne0$; and for all $u\in\mathcal U$ and $1\le i<n$ the span of
$\{u^{n-i}x^i:x\in V\}$ has dimension at least $\dim V$.
\end{proposition}

\begin{proof}
Let $\beta$ be the coordinates of a basis $b_0,\dots,b_{d-1}$ of $V$, $v_y=\sum_ky_kb_k$, and
$1\le i<n$. By the expansion in the proof of \cref{lem:powertest}, $v_z^{n-i}v_y^i$ lies in the
finite-dimensional span of the products $b_wb_{w'}$, and its coordinates $\Phi_j(z,y)$ there are
forms of degree $n$, of degree $i$ in $y$. So $v_z\in\mathcal U$ if and only if, for each $i$, $0$
is the only common zero of the forms $\Phi_j(z,\cdot)$.

The zero set $Y_i$ of the $\Phi_j$ is stable under $y\mapsto ty$, as $(ty)^i=t^iy^i$, and meets the
diagonal only at $0$, since $v_z^{n-i}v_z^i=v_z^n$. \Cref{lem:dependence} with the forms $z_k-y_k$
gives nonzero relations $P_k(y_k,z)=0$ on $Y_i$. A nonzero coefficient $c_k(z)$ of $P_k$ as a
polynomial in its first argument forces $y_k=0$ on $Y_i$ wherever $c_k(z)\ne0$, since otherwise
scaling $y$ makes $P_k(\cdot,z)$ vanish on $F$. A point $z$ where the product of all $c_k$ over all
$i$ is nonzero gives $v_z\in\mathcal U$.

For openness let $u\in\mathcal U$ and $z_0=\beta(u)$. The first step of the proof of
\cref{lem:dependence}, with $\mathcal E=\emptyset$ and the forms $\Phi_j(z_0,\cdot)$, gives $M_0\ge i$
and $y_k^{M_0}=\sum_jg_{kj}\Phi_j(z_0,\cdot)$ on $F^d$, hence as polynomials since $F$ is infinite;
taking components of degree $M_0$ makes each $g_{kj}$ homogeneous of degree $M_0-i$. A monomial of
degree $M=dM_0+i$ has an exponent at least $M_0$, so every monomial of degree $M$ in $y$ is
$\sum_jg_j\Phi_j(z_0,\cdot)$ with $g_j$ homogeneous of degree $M-i$. Let $\mathsf A(z)$ be the matrix whose rows are indexed by the monomials of degree
$M$ in $y$ and whose column $(\gamma,j)$, for a monomial $\gamma$ of degree $M-i$, holds the
coefficients of $\gamma\,\Phi_j(z,\cdot)$; the coefficients of the $g_j$ give a matrix $\mathsf B$
with $\mathsf A(z_0)\mathsf B=1$. Then $q_i(z)=\det(\mathsf A(z)\mathsf B)$ is a polynomial with
$q_i(z_0)=1$, and where $q_i(z)\ne0$ every monomial $y_k^M$ is a combination of the
$\gamma\,\Phi_j(z,\cdot)$, so the common zeros of the $\Phi_j(z,\cdot)$ are $0$; take
$q=\prod_iq_i$.

Finally, applying \cref{lem:powertest} to $\pi\circ L$ with $\pi\colon A\to W$ linear and the
identity on $W$ shows: if $W\subseteq A$ is finite-dimensional, $L\colon A\to A$ is linear,
$L(v^{m+1})\in W$ for $v\in V$, and $L(v^{m+1})=0$ for $v\in V$ implies $v=0$, then
$\dim V\le\dim W$. Apply this to left multiplication by $u^{n-i}$, $m=i-1$ and the span $W$ of the
$u^{n-i}x^i$, $x\in V$, which is finite-dimensional by the expansion.
\end{proof}

\section{Moving a kernel along a line}\label{sec:motion}


When the rank at $u$ is maximal, a vector killed by $u^j$ modulo the socle continues to a polynomial
curve whose value at $t$ is killed by $(u+tz)^j$ modulo the socle for all but finitely many $t$. Its coefficient of $t$, read in two
directions, gives the mixed products of \cref{lem:mixed}, from which \cref{lem:translation} derives
the formulas for $(uy+z)^n$ used in \cref{sec:layers}.

\begin{lemma}\label{lem:lifting}
Let $F$ be a field and $E,W$ vector spaces over $F$ with $W$ finite-dimensional. For $K\ge1$ and
linear maps $\Phi_0,\dots,\Phi_{K-1}\colon E\to W$ put $\Phi(t)=\sum_{m<K}t^m\Phi_m$ for $t\in F$.
\begin{enumerate}[label=(\roman*)]
\item Only finitely many $t\in F$ have $\rk\Phi(t)<\rk\Phi_0$.
\item Let $\rk\Phi(t)\le\rk\Phi_0$ for all $t\in F$ and let $x\in E$ with $\Phi_0x=0$. There are
$N\ge1$ and $c_0,\dots,c_{N-1}\in E$ with $c_0=x$ and $\Phi(t)\bigl(\sum_{k<N}t^kc_k\bigr)=0$ for all
but finitely many $t\in F$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $r=\rk\Phi_0$, choose $h_1,\dots,h_r\in E$ with $\Phi_0h_1,\dots,\Phi_0h_r$ a basis of the image,
and extend the coordinates in this basis to a linear $\varphi\colon W\to F^r$. The polynomial matrix
$B(t)=\bigl(\varphi(\Phi(t)h_j)_i\bigr)_{i,j}$ has $B(0)=1$; where $\det B(t)\ne0$ the
$\Phi(t)h_j$ are independent, which gives (i). For (ii) put
\[
c(t)=\det B(t)\,x-\sum_{j=1}^r\bigl(\adj B(t)\,\varphi(\Phi(t)x)\bigr)_jh_j ,
\]
with constant term $x$ as $\varphi(\Phi_0x)=0$. If $\det B(t)\ne0$, the $\Phi(t)h_j$ span the
image of $\Phi(t)$ by the rank bound, so $\Phi(t)c(t)=\sum_j\beta_j\Phi(t)h_j$, and applying
$\varphi$ gives $B(t)\beta=\det B(t)\varphi(\Phi(t)x)-B(t)\adj B(t)\varphi(\Phi(t)x)=0$, so $\beta=0$.
\end{proof}

Let $V$ be a vector space over $F$. A map $M\colon V\to\operatorname{Hom}_F(E,W)$ is a \emph{line
family} if for all $v,w\in V$ there are $K\ge1$ and $\Phi_0,\dots,\Phi_{K-1}$ as above with
$M(v+tw)=\Phi(t)$ for all $t\in F$. Let $\operatorname{Max}(M)$ be the set of $v\in V$ with
$\rk M(w)\le\rk M(v)$ for all $w\in V$, and call $O\subseteq V$ \emph{open along lines} if for all
$v\in O$ and $w\in V$ only finitely many $t\in F$ have $v+tw\notin O$. As ranks are bounded by
$\dim W$, $\operatorname{Max}(M)$ is nonempty for every map $M$, also when $V$ is only an abelian
group. If $M$ is a line family, $\operatorname{Max}(M)$ is open along lines: by
\cref{lem:lifting}(i) for $M(v+tw)=\Phi(t)$, off a finite set $\rk M(v+tw)\ge\rk M(v)$, the maximum.
The intersection of two sets $O_1,O_2$ open along lines is open along lines, as the exceptional sets
unite; if $F$ is infinite and $v_i\in O_i$, only finitely many $t$ have $v_1+t(v_2-v_1)\notin O_1$
or $v_2+(1-t)(v_1-v_2)\notin O_2$, and both points are equal, so $O_1\cap O_2\ne\emptyset$.

For the rest of this section, $F$ is a field and $A$ a finite-dimensional
vector space over $F$ with a commutative associative product. Powers of elements of $A$ are taken in
the unitisation $\uz A$ of \cref{sec:conventions}, with $A$ identified with $\{0\}\times A$; for
exponents at least $1$ these are the positive powers of \cref{sec:conventions}. For $c\in\uz A$ let
$\Mul c\colon A\to A$, $x\mapsto cx$. An element $r\in\uz A$ \emph{annihilates $A$} if $rx=0$ for all
$x\in A$; for $r\in A$ this means $r\in\soc A=\{x\in A:xA=0\}$. These elements form an ideal of $\uz A$, and if
$k\in\N$ has $k_F\ne0$ and $kr$ annihilates $A$, so does $r$. For $j\in\N$ and $u\in A$ let
\[
L_j(u)\colon A\to A/\soc A,\qquad x\mapsto u^jx+\soc A ,
\]
so that $L_j(u)x=0$ exactly when $u^jx$ annihilates $A$. Since
$(v+tw)^j=\sum_{m\le j}t^m\binom jm w^mv^{j-m}$ in $\uz A$, the map $u\mapsto\pi\circ\Mul{u^j}\circ\sigma$
is a line family for all linear maps $\pi$ and $\sigma$; in particular $L_j$ and $u\mapsto\Mul{u^j}$
are line families.

\begin{lemma}\label{lem:mixed}
Let $F$ be infinite, $j\in\N$, $u\in\operatorname{Max}(L_j)$, and let $x,w\in A$ be such that $u^jx$
and $u^jw$ annihilate $A$.
\begin{enumerate}[label=(\roman*)]
\item If $j_F\ne0$, then $u^{j-1}xw$ annihilates $A$.
\item If $i_F\ne0$ for $1\le i\le j$, then $u^{j-m}x^mw$ annihilates $A$ for every $m\le j$.
\end{enumerate}
\end{lemma}

\begin{proof}
If $Q\in\uz A[t]$ and $Q(t)$ annihilates $A$ for infinitely many
$t\in F$, then every coefficient $Q_k$ annihilates $A$: for $b\in A$ and a linear form $\ell$ on
$\uz A$, the polynomial $\ell(Q(t)b)$ over $F$ has infinitely many roots, so every coefficient
$Q_kb$ of $Qb$ vanishes. Second, for $y\in A$, \cref{lem:lifting}(ii) applied to $L_j$ along the
line $u+ty$, whose rank hypothesis is $u\in\operatorname{Max}(L_j)$, gives
$c(t)=\sum_{k<N}t^kc_k$ with $c_0=x$ such that $(u+ty)^jc(t)$ annihilates $A$ for all but finitely
many $t$; put $c_1=0$ if $N=1$. From $(PQ)_1=P_0Q_1+P_1Q_0$ and $(P^q)_1=qP_0^{q\tm1}P_1$, the
coefficient of $t$ in $(u+ty)^pc(t)^q$ is
\begin{equation}\label{eq:motion-coefficient}
qu^px^{q\tm1}c_1+pu^{p\tm1}yx^q\qquad(p,q\in\N).
\end{equation}

(i) Let $z\in A$ and take the curve for $y=z$. As $F$ is infinite, \eqref{eq:motion-coefficient} with
$p=j$, $q=1$ shows that $u^jc_1+ju^{j-1}zx$ annihilates $A$. Multiplying by $w$ and using
$u^jc_1w=(u^jw)c_1=0$ gives $j\,u^{j-1}xwz=0$, hence $u^{j-1}xwz=0$ since $j_F\ne0$. As $z$ is
arbitrary, $u^{j-1}xw$ annihilates $A$.

(ii) We induct on $m$, for all $u\in\operatorname{Max}(L_j)$ and all $x,w$ at once. For $m=0$ the
claim is the hypothesis on $w$, and for $m=1$ it is (i). Let $1\le m<j$ and assume the claim for
$m$. Take the curve for $y=w$. As $\operatorname{Max}(L_j)$ is open along lines, also
$u+tw\in\operatorname{Max}(L_j)$ for all but finitely many $t$; let $T$ be the infinite set of $t$
at which both properties hold. By \eqref{eq:motion-coefficient} with $p=j$, $q=1$ the element
$u^jc_1+ju^{j-1}wx$ annihilates $A$, and so does $u^{j-1}wx$ by (i) with $x$ and $w$ exchanged;
hence $u^jc_1$ annihilates $A$. For $t\in T$ the induction hypothesis at the point $u+tw$, with
both vectors equal to $c(t)$, shows that $(u+tw)^{j-m}c(t)^{m+1}$ annihilates $A$. By
\eqref{eq:motion-coefficient} with $p=j-m$, $q=m+1$ so does
\[
(m+1)\,u^{j-m}x^mc_1+(j-m)\,u^{j-m-1}x^{m+1}w .
\]
The induction hypothesis at $u$ for the vectors $x$ and $c_1$ shows that the first term annihilates
$A$. Hence $(j-m)\,u^{j-(m+1)}x^{m+1}w$ annihilates $A$, and $(j-m)_F\ne0$ because
$1\le j-m\le j$.
\end{proof}

For $n\in\N$ let
\[
G_n=\operatorname{Max}(L_{n\tm2})\cap\operatorname{Max}(L_{n\tm1})\cap
\operatorname{Max}\bigl(u\mapsto\Mul{u^{n\tm1}}\bigr)\subseteq A .
\]

\begin{lemma}\label{lem:translation}
Let $n\in\N$.
\begin{enumerate}[label=(\roman*)]
\item If $F$ and $A$ lie in the universe of \cref{sec:conventions}, then $G_n$ is open along lines,
and it is nonempty if $F$ is infinite.
\end{enumerate}
Suppose from now on that $F$ is infinite and $i_F\ne0$ for $1\le i<n$.
\begin{enumerate}[label=(\roman*),resume]
\item Let $u\in\operatorname{Max}(L_{n\tm1})$ and let $z\in A$ be such that $u^{n\tm1}z$ annihilates
$A$. Then $(u+z)^na=u^na$ for every $a\in A$, that is, $\Mul{(u+z)^n}=\Mul{u^n}$, and
$(u+z)^{n\tm1}h$ annihilates $A$ for every $h\in A$ such that $u^{n\tm1}h$ annihilates $A$. If
$n\ge1$, then $z^n$ annihilates $A$. If $n\ge2$, then $(uy+z)^n=u^ny^n+z^n$ for every $y\in A$.
\item If $n\ge2$, $u\in\operatorname{Max}(L_{n-2})$ and $z\in A$ with $u^{n-2}z=0$, then
$(uy+z)^n=u^ny^n$ for every $y\in A$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The three maps are line families by the remark before \cref{lem:mixed}, so the three sets are
open along lines and nonempty by the paragraph after \cref{lem:lifting}, and so is their
intersection $G_n$ when $F$ is infinite; an
intersection of sets open along lines is open along lines for every $F$.

(ii) For $1\le m\le n$, \cref{lem:mixed}(ii) with $j=n-1$, $x=w=z$ and exponent $m-1$ shows that
$u^{n-m}z^m$ annihilates $A$. In
\[
(u+z)^na=\sum_{m\le n}\tbinom nm z^mu^{n-m}a
\]
every term with $m\ge1$ therefore vanishes, which leaves $u^na$. Likewise
$(u+z)^{n\tm1}h=\sum_{m\le n\tm1}\binom{n\tm1}m u^{n\tm1-m}z^mh$, and each term annihilates $A$ by
\cref{lem:mixed}(ii) with $j=n\tm1$, $x=z$, $w=h$ and exponent $m$. If $n\ge1$, the case $m=n$ above says that
$z^n$ annihilates $A$. Finally, for $n\ge2$,
\[
(uy+z)^n=\sum_{m\le n}\tbinom nm\,\bigl(u^{n-m}z^m\bigr)\,y^{n-m},
\]
and for $1\le m\le n-1$ the factor $y^{n-m}$ lies in $A$, so the term vanishes; the terms $m=0$ and
$m=n$ are $u^ny^n$ and $z^n$.

(iii) For $n=2$ the hypothesis is $z=0$, and $(uy)^2=u^2y^2$. Let $n\ge3$; then $u^{n-2}z=0$
annihilates $A$, and $i_F\ne0$ for $1\le i\le n-2$. For $1\le m<n$, \cref{lem:mixed}(ii) with $j=n-2$, $x=w=z$ and
exponent $m-1$ shows that $u^{n-1-m}z^m$ annihilates $A$, and multiplying by
$u$ gives $u^{n-m}z^m=0$. For $m=n$ the exponent $n-2$ shows that $z^{n-1}$ annihilates $A$, so
$z^n=0$. In the expansion of $(uy+z)^n$ displayed in (ii) only the term $u^ny^n$ remains.
\end{proof}

\section{Two estimates for the last layer}\label{sec:layers}


This section proves $\BP Fn$ over algebraically closed $F$ when $i_F\ne0$ for $1\le i<n$
(\cref{prop:induction}): a generic $u$ cuts $A$ into layers, a subspace with $\NP nV$ is bounded
twice through two cones in $Q=A/\ker\Mul{u^n}$ (\cref{prop:estimates}), and induction on $\dim A$
combines the bounds. The generic multiplication, the identification of $Q$ with $u^nA$ and the
removal of part of the socle follow the method recalled in the introduction (\cref{sec:intro}).

\subsection{Layers and cones}\label{sec:layers-setting}

Let $F$ be a field and $A$ an $F$-vector space with a commutative associative product; $\uz A$,
$\Mul c$, $\soc A$ and $L_j(v)$ are as before \cref{lem:mixed}, now for this $A$. For all $n\in\N$,
powers in multiplication operators are taken in $\uz A$, so that $\Mul{v^0}$ is the identity. Put
$D_v=v^nA$. For $n\ge1$ also define
\[
P_v=\ker L_{n-1}(v),\qquad r_v=\dim\bigl((v^{n-1}P_v+D_v)/D_v\bigr).
\]
In formulas involving $P$ or $r$ below we assume $n\ge1$.
For $n\ge2$ we call $u$ \emph{generic} for $n$ if $u\in G_n$; by \cref{lem:translation}(i) such
$u$ exist if $A$ is finite-dimensional and $F$ algebraically closed. For $u\in A$ write
$T=\Mul u$, so $T^i=\Mul{u^i}$, and put
\[
D=D_u,\quad P=P_u,\quad r=r_u,\quad s=\dim(\soc A\cap D),\quad h_i=\dim(T^iA\cap\ker T).
\]
The numbers $h_i$ are the \emph{layer dimensions}. Let $Q=A/\ker\Mul{u^n}$, let
$\theta\colon Q\to A$ be $\theta(\bar y)=u^ny$, and let $J=\theta^{-1}(\soc A)$. The two forbidden
cones are
\[
X_0=\{q\in Q:q^n=0\},\qquad X_J=\{q\in Q:q^n\in J\},
\]
where $q^n$ is the positive power for the product of $Q$ in \cref{prop:estimates}(a); if $A$ is
finite-dimensional and $n\ge1$, they are cones containing $0$, as preimages of subspaces under the
homogeneous polynomial map $q\mapsto q^n$ of degree $n$. A subspace $U$ \emph{avoids} a set $X$ if
$U\cap X=\{0\}$.

\begin{lemma}\label{lem:ranks}
Let $M$ be a finite-dimensional vector space over a field $F$, and for a subspace $N$ let
$\pi_N\colon M\to M/N$ be the quotient map.
\begin{enumerate}[label=(\alph*)]
\item Let $(T_j)_{j\in\N}$ be linear endomorphisms of $M$ with $T_{j+1}=T_1T_j=T_jT_1$ for all $j$,
and put $h_j=\dim(T_jM\cap\ker T_1)$. Then $\dim T_jM=\dim T_{j+1}M+h_j$ and
$\dim M=\dim(T_1M+\ker T_j)+h_j$ for all $j\in\N$.
\item For every linear endomorphism $T$ of $M$ and subspaces $E_1,E_2\subseteq M$ with
$E_2\subseteq TM$,
$\dim\pi_{E_2}T(\ker\pi_{E_1}T)+\dim(E_1\cap E_2)+\rk\pi_{E_1}T=\rk T$. In particular, if $A$ is
finite-dimensional, then $r_v+\dim(\soc A\cap D_v)+\rk L_{n-1}(v)=\rk\Mul{v^{n-1}}$ for all
$n\ge1$ and $v\in A$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $T_1$ maps $T_jM$ onto $T_{j+1}M$ with kernel $T_jM\cap\ker T_1$, which gives the identity by
rank--nullity. As $T_{j+1}M=T_j(T_1M)\subseteq T_jM$, the map $\Phi=\pi_NT_j$ with $N=T_{j+1}M$ has
rank $\dim T_jM-\dim N=h_j$. If $\Phi a=0$, then $T_ja=T_jT_1b$ for some $b$, so
$a=T_1b+(a-T_1b)\in T_1M+\ker T_j$; conversely $\Phi$ vanishes on $T_1M$ and on $\ker T_j$. So
$\ker\Phi=T_1M+\ker T_j$, and rank--nullity for $\Phi$ gives the second identity.
(b) $T$ maps $\ker\pi_{E_1}T$ onto $TM\cap E_1$; count $\pi_{E_1}$ on $TM$ and $\pi_{E_2}$ on
$TM\cap E_1$, whose kernel is $E_1\cap E_2$ as $E_2\subseteq TM$. For the last assertion take
$T=\Mul{v^{n-1}}$, $E_1=\soc A$ and $E_2=D_v\subseteq v^{n-1}A$.
\end{proof}

\subsection{The cost of the kernel}\label{sec:layers-cost}

\begin{proposition}\label{prop:cost}
Let $F$ be algebraically closed, $A$ a finite-dimensional $F$-vector space with a commutative
associative product, $n\ge2$ with $i_F\ne0$ for every integer $1\le i<n$, and $u\in A$ generic for $n$.
\begin{enumerate}[label=(\alph*)]
\item For every $z\in P$, the linear map $P\to A/D$, $x\mapsto z^{n-1}x+D$, has rank at most $r$.
\item Every subspace $U\subseteq P$ such that $z\in U$ and $z^n\in D$ imply $z=0$ satisfies
$\dim U\le r$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) For $t\in F$ we have $tz\in P$, so \cref{lem:translation} gives $(u+tz)^na=u^na$ for all $a\in A$,
hence $D_{u+tz}=D$, and $P\subseteq P_{u+tz}$. The maps $L_{n-1}(u+tz)$ and $\Mul{(u+tz)^{n-1}}$
depend polynomially on $t$, so by \cref{lem:lifting} their ranks are at least those at $t=0$ outside
a finite set $B_1\subseteq F$; as $u$ is generic, they are equal there. For $t\notin B_1$ the equality
of the ranks of $L_{n-1}$ gives $\dim P_{u+tz}=\dim P$, so $P_{u+tz}=P$; and \cref{lem:ranks}(b) at
$u$ and at $u+tz$, whose terms other than $r$ coincide, gives $r_{u+tz}=r$. Now consider the reverse
line: the map $R_b\colon P\to A/D$, $x\mapsto(z+bu)^{n-1}x+D$, depends polynomially on $b$, so by
\cref{lem:lifting} $\rk R_b\ge\rk R_0$ outside a finite set $B_2$. As $F$ is infinite, there is
$b\ne0$ with $b\notin B_2$ and $b^{-1}\notin B_1$. Since
$(z+bu)^{n-1}=b^{n-1}(u+b^{-1}z)^{n-1}$ and $b^{n-1}\ne0$,
\[
\rk R_0\le\rk R_b=\dim\bigl(((u+b^{-1}z)^{n-1}P+D)/D\bigr)=r_{u+b^{-1}z}=r,
\]
where the second equality uses $P=P_{u+b^{-1}z}$ and $D=D_{u+b^{-1}z}$.

(b) The subspace $D$ is an ideal, since $x(u^na)=u^n(xa)$, so $A/D$ carries the quotient product,
which is associative, as quotients by ideals inherit the product. Let $\bar U$ be the image of $U$ in $A/D$. If $z\in U$
and $\bar z^n=0$, then $z^n\in D$, so $z=0$; hence $\NP n{\bar U}$. By \cref{prop:multipliers} with
$i=1$ there is $z_0\in U$ with $\bar z_0^{\,n-1}\bar x\ne0$ for every nonzero $\bar x\in\bar U$. Let
$R\colon P\to A/D$ be $x\mapsto z_0^{n-1}x+D$, so $R(x)=\bar z_0^{\,n-1}\bar x$. Let $h\in U$ with
$R(h)=0$. If $\bar h\ne0$, this contradicts the choice of $z_0$. If $\bar h=0$, then $h\in D$, so
$h^n=h^{n-1}h\in D$ and $h=0$. Thus $U\cap\ker R=0$, and by (a), applied to $z_0\in P$,
$\dim U=\dim R(U)\le\rk R\le r$.
\end{proof}

\subsection{Two estimates}\label{sec:layers-estimates}

Both estimates write an element of $V$ as $x=uy+z$ and replace $x^n$ by a power computed from $y$,
by \cref{lem:translation}. In the first $z$ lies in $\ker T^{n-2}$ and $x^n=u^ny^n$, so the loss is
the layer $h_{n-2}$. In the second $z$ lies in $P$ and $x^n=u^ny^n+z^n$ lies in $\soc A$ as soon as
$u^ny^n$ does; the extra $z^n$ costs $r$ by \cref{prop:cost}, and $r$ is already deducted from the
layer $h_{n-1}$ by rank--nullity for $x\mapsto u^{n-1}x+D$.

In the second estimate the condition on $x=uy+z$ is split between two cones: $y$ lies in the cone
$Y$ of $A$ where $u^ny^n\in\soc A$, and $z$ in the cone $Z$ of $P$ where $z^n\in D$. A linear
section of $(y,z)\mapsto uy+z$ carries the relevant part of $V$ to a subspace $L$ of $A\times P$
on which the homogeneous polynomial map $(y,z)\mapsto u^ny^n+z^n$, taken modulo a complement $C$ of $\soc A\cap D$ in $A$, vanishes on $(Y\times Z)\cap L$ only at $0$. \Cref{lem:comparison}(i) then bounds
$\dim L$ by the dimensions of maximal subspaces avoiding $Y$ and $Z$ and by $s$. The one avoiding
$Y$ embeds in $Q$ and avoids $X_J$, and the one avoiding $Z$ has dimension at most $r$ by
\cref{prop:cost}(b), which cancels the deduction from $h_{n-1}$.

\begin{proposition}\label{prop:estimates}
Let $F$ be a field, $A$ an $F$-vector space with a commutative associative product, $n\in\N$ and
$u\in A$, and let $Q$, $\theta$ and $J$ be as in \cref{sec:layers-setting}.
\begin{enumerate}[label=(\alph*)]
\item $\ker\Mul{u^n}$ is an ideal of $A$, and the quotient product on $Q$ is commutative
associative, with positive powers $\bar y^m=\overline{y^m}$ for $y\in A$ and $m\in\N$. The map $\theta$ is well defined, linear and injective with image $D_u$, and
$\dim Q=\dim D_u$. One has $qk=kq=0$ for all $q\in Q$ and $k\in J$, and
$\dim J=\dim(\soc A\cap D_u)$.
\end{enumerate}
Suppose moreover that $F$ is algebraically closed, $A$ is finite-dimensional, $n\ge2$, $i_F\ne0$ for
every integer $1\le i<n$, $u$ is generic for $n$, and $V\subseteq A$ is a subspace with $\NP nV$.
\begin{enumerate}[label=(\alph*),resume]
\item If $V_0\subseteq Q$ is a subspace with $\dim U\le\dim V_0$ for every subspace $U\subseteq Q$
avoiding $X_0$, then $\dim V\le h_{n-2}+\dim V_0$.
\item If $V_1\subseteq Q$ is a subspace with $\dim U\le\dim V_1$ for every subspace $U\subseteq Q$
avoiding $X_J$, then $\dim V\le h_{n-1}+\dim V_1+\dim J$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) In $\uz A$, $u^n(xy)=x(u^ny)$, so $\ker\Mul{u^n}$ is an ideal, and the quotient by this ideal
inherits the product, commutative and associative, with $\bar y^m=\overline{y^m}$. By definition of the kernel, $\theta$ is well defined and injective, with image
$u^nA=D_u$. For $q=\bar y$ and $k=\bar w$ with $u^nw\in\soc A$ one has
$\theta(qk)=u^nyw=y(u^nw)=0$, so $qk=0$, and $kq=qk$. Finally $\theta$ maps $J$ isomorphically
onto $\soc A\cap D_u$.

(b) Put $W=TA+\ker T^{n-2}$. By \cref{lem:ranks}(a) for $T_j=T^j$ and $j=n-2$,
$\dim A\le\dim W+h_{n-2}$; with $\dim V+\dim W=\dim(V+W)+\dim(V\cap W)\le\dim A+\dim(V\cap W)$
this gives $\dim V\le h_{n-2}+\dim(V\cap W)$. The map $(y,z)\mapsto uy+z$ from $A\times\ker T^{n-2}$
has image $W$; lifting a basis gives a linear section $x\mapsto(y_x,z_x)$ on $V\cap W$. Then
$x=uy_x+z_x$ and \cref{lem:translation} gives $x^n=u^ny_x^n$. Let $\tau(x)=\bar y_x\in Q$. If
$\tau(x)^n=0$, that is $\overline{y_x^n}=0$, then $u^ny_x^n=0$, so $x^n=0$ and $x=0$ by $\NP nV$.
Hence $\tau$ is injective and $\tau(V\cap W)$ avoids $X_0$, so $\dim(V\cap W)\le\dim V_0$.

(c) Put $W=TA+P$ and $\Phi=\pi_DT^{n-1}\colon A\to A/D$, with $\pi_D$ the quotient map, so that $\Phi(P)=(u^{n-1}P+D)/D$ has
dimension $r$. As in the proof of \cref{lem:ranks}(a) for $T_j=T^j$ and $j=n-1$, $\Phi$ has rank
$h_{n-1}$ and $\ker\Phi\subseteq TA+\ker T^{n-1}\subseteq W$, the last as $\ker T^{n-1}\subseteq P$.
Rank--nullity for $\Phi$ on $W$, which contains $P$ and $\ker\Phi$, gives
$\dim W\ge\dim\Phi(P)+\dim\ker\Phi=r+\dim A-h_{n-1}$, and as in (b)
\[
\dim V\le h_{n-1}-r+\dim(V\cap W).
\]
Take a linear section $\sigma$ of $(y,z)\mapsto uy+z$ from $A\times P$ onto $W$, restricted to
$V\cap W$; it is injective, and $L=\sigma(V\cap W)$ has $\dim L=\dim(V\cap W)$. Consider the cones
\[
Y=\{y\in A:u^ny^n\in\soc A\},\qquad Z=\{z\in P:z^n\in D\}.
\]
By \cref{lem:comparison}(iii), from the zero subspace, there are $U_Y\subseteq A$ avoiding $Y$ with
$A=Y+U_Y$ and $U_Z\subseteq P$ avoiding $Z$ with $P=Z+U_Z$. Let $G(y,z)=u^ny^n+z^n$, a homogeneous
polynomial map of degree $n$ on $A\times P$, and
let $C$ be a complement of $\soc A\cap D$ in $A$. If $(y,z)=\sigma(x)\in(Y\times Z)\cap L$ and
$G(y,z)\in C$, then $u^ny^n\in\soc A$ as $y\in Y$, $z^n\in\soc A$ by \cref{lem:translation},
$u^ny^n\in D$ and $z^n\in D$ as $z\in Z$, so $G(y,z)\in\soc A\cap D$ and $G(y,z)=0$; by \cref{lem:translation} again
$x^n=(uy+z)^n=G(y,z)=0$, so $x=0$ and $(y,z)=0$. The projection
$H\colon A\times P\to(A/U_Y)\times(P/U_Z)$ maps $Y\times Z$ onto the target. \Cref{lem:comparison}(i)
with the cone $Y\times Z$, the subspace $L$, the map $G$ with the subspace $C$, and $H$ with the whole
target and the zero subspace gives
\[
(\dim A-\dim U_Y)+(\dim P-\dim U_Z)+\dim L+(\dim A-s)\le\dim A+\dim P+\dim A,
\]
that is, $\dim L\le\dim U_Y+\dim U_Z+s$.
By \cref{prop:cost}(b), $\dim U_Z\le r$. If $y\in U_Y$ and $\bar y^n\in J$, then
$\theta(\overline{y^n})=u^ny^n\in\soc A$, so $y\in Y\cap U_Y$ and $y=0$; hence $y\mapsto\bar y$
embeds $U_Y$ in $Q$ with image avoiding $X_J$, and $\dim U_Y\le\dim V_1$. Therefore
\[
\dim V\le h_{n-1}-r+\dim V_1+r+s=h_{n-1}+\dim V_1+s,
\]
and $s=\dim J$ by (a).
\end{proof}

\subsection{The induction}\label{sec:layers-induction}

\begin{proposition}\label{prop:induction}
Let $F$ be an algebraically closed field and $n>0$ an integer with $i_F\ne0$ for every integer
$1\le i<n$. Then $\BP Fn$ holds.
\end{proposition}

\begin{proof}
For $n=1$ use $\dim V\le\dim A$. For $n\ge2$ we prove $n\dim V\le\dim A$ by strong induction
on $N=\dim A$, for all $A$, products and $V$ as in the definition of $\BP Fn$ in
\cref{sec:conventions}. If $N=0$, then $\dim V=0$. Let $N>0$, choose $u$ generic for $n$
(\cref{lem:translation}) and use the notation of \cref{sec:layers-setting}. We choose subspaces
$V_1\subseteq V_0$ of $Q$ and a subspace $K\subseteq J$ and show, with $v=\dim V$ and
$v_i=\dim V_i$,
\[
v\le h_{n-2}+v_0,\qquad v\le h_{n-1}+v_1+s,\qquad
s+v_1\le\dim K+v_0,\qquad nv_0+\dim K\le\dim D .
\]
Then, multiplying the first inequality by $n-1$ and adding the second,
\[
nv\le(n-1)h_{n-2}+h_{n-1}+(n-1)v_0+v_1+s\le(n-1)h_{n-2}+h_{n-1}+nv_0+\dim K
\le(n-1)h_{n-2}+h_{n-1}+\dim D\le\dim A;
\]
for the last step, \cref{lem:ranks}(a) for $T_j=T^j$, summed over $j<n$, gives
$\dim A=\dim D+\sum_{j<n}h_j$, and $h_j\ge h_{n-2}$ for $j\le n-2$ as $T^{j+1}A\subseteq T^jA$.
The subspace $V_1$ is chosen first because the third inequality compares $V_1$ with $V_0$ inside
$V_0$, which needs $V_1\subseteq V_0$; $K$ is chosen afterwards so that $V_0$ keeps the
nonvanishing condition in $Q/K$, which the fourth inequality needs.

If $\dim D=\dim A$, then $D=A$, and by induction on $k$ every $a\in A$ equals
$u^{nk}b$ for some $b$. Take $k$ with $\Zv k$; then $u^{nk}b$ is a product of length
$nk+1\ge k$, so it vanishes under $\Zv k$, and $A=0$, a contradiction.
Hence $\dim Q=\dim D<\dim A$ by \cref{prop:estimates}(a).

By \cref{lem:comparison}(iii), from the zero subspace, there is $V_1\subseteq Q$ avoiding $X_J$ with
$\dim U\le\dim V_1$ for every $U$ avoiding $X_J$. As $0\in J$, $X_0\subseteq X_J$, so $V_1$ avoids
$X_0$, and \cref{lem:comparison}(iii) gives $V_0\supseteq V_1$ avoiding $X_0$ with
$\dim U\le\dim V_0$ for every $U$ avoiding $X_0$. \Cref{prop:estimates}(b),(c) give the first two
inequalities.

On $V_0$ let $G(q)=q^n\in Q$ and $X=G^{-1}(J)$, a cone stable under scaling with $0\in X$. As $V_0$
avoids $X_0$, \cref{lem:comparison}(ii) with the zero subspace inside $J$ gives $K\subseteq J$ such
that $q\in X$ and $G(q)\in K$ imply $q=0$, and every element of $J$ is $G(q)+k$ with $q\in X$,
$k\in K$. \Cref{lem:comparison}(i) on $E=V_0$ with the cone $X$, the subspace $V_1\subseteq V_0$, the
zero map of degree $1$ with the whole of $V_0$, and the map $G$ with $C_0=J$ and the subspace $K$,
gives $\dim J+v_1+v_0\le\dim K+v_0+v_0$, the third inequality as $\dim J=s$; here $X\cap V_1=0$
because $V_1$ avoids $X_J$.

By \cref{prop:estimates}(a), $K$ annihilates $Q$, so $K$ is an ideal, and $Q/K$ with the quotient
product is commutative associative and nilpotent, as quotients by ideals inherit these properties
(twice). If $q\in V_0\cap K$, then $q^n=q^{n-1}q=0$, so $q=0$; hence $V_0$ maps injectively to
$Q/K$. The image $\bar V_0$ satisfies $\NP n{\bar V_0}$: if $q\in V_0$ and $q^n\in K\subseteq J$,
then $q\in X$ and $q=0$. As $\dim(Q/K)=\dim D-\dim K<N$, the induction hypothesis gives the fourth
inequality.
\end{proof}

\section{Frobenius and the field condition}\label{sec:fields}


This section completes \cref{thm:A}.

\subsection{The Frobenius power map}\label{sec:fields-frobenius}

For a ring $R$, an $R$-module $A$ with a product and $k\in\N$, let $\Rq k$ be the span of
$\{x^k:x\in A\}$. Throughout, $p$ is a prime, $a\in\N$ and $q=p^a$. Let $R$ be a ring of
characteristic $p$ and $A$ an $R$-module with a commutative associative product. The unitisation
$\uz A$ of \cref{sec:conventions} has characteristic $p$, and $x\mapsto(0,x)$ is injective and
multiplicative, so the binomial theorem in $\uz A$ gives $(x+y)^q=x^q+y^q$ for $x,y\in A$, and by
induction $(\sum_{i\in s}x_i)^q=\sum_{i\in s}x_i^q$ for every finite family. If $R=F$ is a field,
then also $(cx)^q=c^qx^q$, so that
\begin{equation}\label{eq:frobenius}
\Bigl(\sum_{i\in s}c_ix_i\Bigr)^q=\sum_{i\in s}c_i^qx_i^q
\end{equation}
for every finite family of $c_i\in F$ and $x_i\in A$: the power map $x\mapsto x^q$ is additive and
semilinear over the Frobenius map $c\mapsto c^q$ of $F$. Hence, for a basis $(b_i)_{i\in I}$ of $A$
with $I$ finite, $\Rq q$ is spanned by the $b_i^q$; and if $F$ is algebraically closed, every
element of $\Rq q$ equals $x^q$ for some $x\in A$, since it is a finite sum $\sum c_ix_i^q$ and
$c_ix_i^q=(d_ix_i)^q$ for $d_i^q=c_i$. Over every field $F$ and for every $F$-vector space $A$ with a
commutative associative product, $\Rq q$ is closed under the product, since the products of its
generators are $x^qy^q=(xy)^q$. Finally, let $\chr F=p$, let $A$ be finite-dimensional, let every
element of $F$ be a $q$-th power in $F$, and let $V\subseteq A$ be a subspace with $\NP qV$. Then
there is a subspace $U\subseteq\Rq q$ with $\dim U=\dim V$ such that every $w\in U$ equals $v^q$ for
some $v\in V$. Indeed, for a basis $v_1,\dots,v_d$ of $V$ let $\Phi(c)=\sum c_iv_i^q$, a linear map
on $F^d$; with $r_i^q=c_i$, \eqref{eq:frobenius} gives $\Phi(c)=(\sum r_iv_i)^q$, so $\Phi(c)=0$
forces $\sum r_iv_i=0$ by $\NP qV$, hence $r=0$ and $c=0$. Take $U=\Phi(F^d)$.

The next inequality is stated by Asgharzadeh and Mahdavi
\cite[Theorem~1.1 and Corollary~1.5]{AsgharzadehMahdaviFormula} over every field of
characteristic $p$.

\begin{lemma}\label{lem:spanbound}
Let $F$ be a field of characteristic $p$ with $p$ prime, $a\in\N$, $A$ a finite-dimensional
$F$-vector space with a commutative associative nilpotent product. Then
$p^a\dim\Rq{p^a}\le\dim A$.
\end{lemma}

\begin{proof}
Step 1 ($F$ algebraically closed, $a=1$). Take a basis $b_1,\dots,b_r$ of $\Rq p$ and, by the
paragraph containing \eqref{eq:frobenius}, $\beta_i$ with $\beta_i^p=b_i$. By \eqref{eq:frobenius},
$(\sum c_i\beta_i)^p=\sum c_i^pb_i$, which vanishes only for $c=0$. So the $\beta_i$ are independent
and their span $V$ satisfies $\NP pV$; as $i_F\ne0$ for $1\le i<p$, \cref{prop:induction} gives
$pr\le\dim A$.

Step 2 ($F$ algebraically closed, every $a$). Induct on $a$ for all $A$; $\Rq1=A$. As $\Rq p$ is
closed under the product, the restricted product on $\Rq p$ has the same powers and is commutative
associative and nilpotent. The span $R'$ of the $p^a$-th powers of elements of $\Rq p$ equals
$\Rq{p^{a+1}}$: by the paragraph containing \eqref{eq:frobenius} these elements are the $x^p$, and
$(x^p)^{p^a}=x^{p^{a+1}}$ in $\uz A$. Induction and Step~1 give
$p^{a+1}\dim\Rq{p^{a+1}}=p\,(p^a\dim R')\le p\dim\Rq p\le\dim A$.

Step 3 (descent). Let $L$ be an algebraic closure of $F$, $e_1,\dots,e_d$ a basis of $A$ and
$\iota\colon A\to L^d$ the coordinate map. The product with the structure constants of $A$ in this
basis is commutative associative and nilpotent on $L^d$, as these identities hold on the vectors
$\iota(e_i)$ and extend by multilinearity, and $\iota$ is multiplicative, so $\iota(x^k)=\iota(x)^k$.
Step~2 gives $p^a\dim_L\Rq{p^a}(L^d)\le d$, and by the paragraph containing \eqref{eq:frobenius} the spaces
$\Rq{p^a}(L^d)$ and $\Rq{p^a}$ are spanned by the $\iota(e_i^{p^a})$ over $L$ and the $e_i^{p^a}$
over $F$. They have equal dimension, since vectors of $F^d$ have the same rank over $F$ and over $L$
(a nonzero maximal minor stays nonzero).
\end{proof}

\subsection{The positive cases}\label{sec:fields-positive}

\begin{proof}[Proof of \cref{thm:A}(1) and of ``$\Leftarrow$'' in \cref{thm:A}(3)]
Let $F$ be algebraically closed and $n>0$. If $\chr F=0$, then $i_F\ne0$ for all $i\ge1$ and
\cref{prop:induction} gives $\BP Fn$. Let $\chr F=p$, $n=qm$ with $q=p^a$, $1\le m<p$, and let $A$
and $V$ with $\NP nV$ be given. Since $v^n=(v^q)^m$ in $\uz A$, $\NP qV$ holds, and
\cref{sec:fields-frobenius} gives $U\subseteq\Rq q$ with $\dim U=\dim V$ consisting of $q$-th
powers of elements of $V$. In $\Rq q$, with the restricted product (same powers, commutative
associative, nilpotent), $U$ satisfies $\NP mU$: if $w=v^q\ne0$, then $v\ne0$ and $w^m=v^n\ne0$. As
$i_F\ne0$ for $1\le i<m$, \cref{prop:induction} in $\Rq q$ and \cref{lem:spanbound} give
$qm\dim V=q\,(m\dim U)\le q\dim\Rq q\le\dim A$.

For ``$\Leftarrow$'', if $t\mapsto t^p$ is onto $F$, every $c\in F$ is a $p^a$-th power by
induction on $a$ ($c=e^p$, $e=d^{p^a}$ give $c=d^{p^{a+1}}$). So \cref{sec:fields-frobenius}
applies to $V$ with $\NP{p^a}V$, and $p^a\dim V\le p^a\dim\Rq{p^a}\le\dim A$ by
\cref{lem:spanbound}.
\end{proof}

\subsection{A missing scalar power}\label{sec:fields-missing}

\begin{proof}[Proof of \cref{thm:A}(4) and of ``$\Rightarrow$'' in \cref{thm:A}(3)]
Let $F$ be a field, $n\ge2$ and $c\in F$ with $t^n\ne c$ for all $t\in F$. Put $A_0=\Chain2n$,
$X=\ce01$ and $Y=\ce11$. By the rule of \cref{sec:chains}, the product of any basis vector with
$\ce kn$ is $0$, so $A_0\ce kn=0$. Hence $I=Fw$ with $w=\ce1n+c\,\ce0n\ne0$ is an ideal; as the
quotient by an ideal inherits the product, $A=A_0/I$ is commutative associative with $\Zv{n+1}$,
and $\dim A=2n-1$. Comparing coefficients with $w$ at $\ce1n$ shows $\ce0n\notin I$, and at
$\ce k1$, where $w$ vanishes as $n\ge2$, that $\bar X,\bar Y$ span a plane $V$. By the formula
$(\sum_kc_k\ce k1)^n=\sum_kc_k^n\ce kn$ of the proof of \cref{cor:sharp},
\[
(s\bar X+t\bar Y)^n=\overline{s^n\ce0n+t^n\ce1n}
=\overline{(s^n-ct^n)\,\ce0n+t^nw}=(s^n-ct^n)\,\overline{\ce0n}.
\]
If this vanishes, $s^n=ct^n$, so $s=0$ when $t=0$, and $(s/t)^n=c$ otherwise, which is excluded.
Thus $\NP nV$. Transport along a linear equivalence $A\to F^{2n-1}$ keeps commutative
associativity, $\Zv{n+1}$ and $\NP nV$, and $2n-1<2n$.

For ``$\Rightarrow$'', let $\chr F=p$, $a>0$ and $\BP F{p^a}$. If $c$ were not a $p$-th power, it
would not be a $p^a$-th power, as $t^{p^a}=(t^{p^{a-1}})^p$, and \cref{thm:A}(4) with $p^a\ge2$
would give a nilpotent example with $2p^a-1<p^a\dim V$, contradicting $\BP F{p^a}$.
\end{proof}

\subsection{The scalar criterion}

\Cref{thm:A}(4) gives the following.

\begin{corollary}\label{cor:fieldobstruction}
Let $F$ be a field and $n\ge2$. If $\BP Fn$ holds, then every element of $F$ is an $n$-th power in
$F$.
\end{corollary}

\begin{proof}
A $c\in F$ that is not an $n$-th power gives, by \cref{thm:A}(4), a nilpotent example on
$F^{2n-1}$ with $2n-1<n\dim V$, contrary to $\BP Fn$.
\end{proof}

For $F=\Q$ and $n=2$, an example on $\Q^2\oplus\Q$ with product $(u,s)(v,t)=(0,u\cdot v)$ is
formally verified by The Omega Institute \cite[theorem \texttt{result}]{OmegaField}, and a problem
file of the same repository proposes a product on $F^2\oplus F$ built from the polar form of an
anisotropic binary quadratic form, for infinite fields of characteristic other than two
\cite[lines 179--190]{OmegaFieldQuestion}. In this direction we note the following. Let $F$ be a
field with $2_F\ne0$ and $a,b,c\in F$ such that $ax^2+bxy+cy^2=0$ implies $x=y=0$ for $x,y\in F$.
Then $b^2-4ac$ is not a square in $F$, and $\BP F2$ fails: $a\ne0$, as otherwise $(1,0)$ is a zero,
and if $s^2=b^2-4ac$, then $x$ with $2ax=s-b$ gives $4a(ax^2+bx+c)=(2ax+b)^2-(b^2-4ac)=0$, so
$(x,1)$ is a nonzero zero; now apply \cref{cor:fieldobstruction}. Moreover, the product
$xy=\bigl(0,0,\,2ax_0y_0+b(x_0y_1+x_1y_0)+2cx_1y_1\bigr)$ on $F^3$ is commutative associative and
satisfies $\Zv3$, and $V=\{x\in F^3:x_2=0\}$ has $\dim V=2$, $\NP2V$ and $\dim F^3<2\dim V$:
a product has first two coordinates $0$ and depends only on those of its factors, so every product
of three factors vanishes in either association; and for $v\in V$,
$v^2=(0,0,2(av_0^2+bv_0v_1+cv_1^2))$, which vanishes only for $v=0$ since $2_F\ne0$.

In terms of the kernel of $x\mapsto x^q$, \cref{thm:A}(3) reads as follows.

\begin{corollary}\label{cor:powerkernel}
Let $p$ be a prime, $F$ a field of characteristic $p$, $a\ge1$ and $q=p^a$.
\begin{enumerate}[label=(\roman*)]
\item For every $F$-vector space $A$ with a commutative associative product, the set
$A_q=\{x\in A:x^q=0\}$ is a subspace of $A$.
\item The following are equivalent: $\BP Fq$ holds; $q\dim(A/A_q)\le\dim A$ for every
finite-dimensional $F$-vector space $A$ with a commutative associative nilpotent product; the map
$t\mapsto t^p$ is a surjection $F\to F$.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) By \eqref{eq:frobenius}, $x\mapsto x^q$ is additive and $(cx)^q=c^qx^q$. (ii) The first and the
last condition are equivalent by \cref{thm:A}(3). Assume $\BP Fq$ and let $V$ be a complement of
$A_q$ in $A$; then $V\cap A_q=0$ is $\NP qV$, and $\dim V=\dim(A/A_q)$. Conversely, if $V$ satisfies
$\NP qV$, then $V\cap A_q=0$, so $V$ embeds in $A/A_q$ and $q\dim V\le q\dim(A/A_q)\le\dim A$.
\end{proof}

\section{Spaces of powers and spaces with prescribed roots}\label{sec:images}


This section concerns subspaces of actual powers. In positive characteristic every space of
$q$-th powers, $q=p^a$, lies in the span $\Rq q$ of \cref{sec:fields-frobenius}, and so does every
space whose nonzero elements have $q$-th roots; following the root of a single vector then reduces
\cref{thm:D}(1) to \cref{thm:A}. Over an algebraically closed field the two constructions of
\cref{thm:B} show that the condition $\IP nW$ alone gives no bound $n\dim W\le\dim A$, for $n=2$
if $2_F\ne0$ and for $n\ge3$ if $n_F\ne0$, and the seven-dimensional one also proves
\cref{thm:D}(2).

\subsection{Prescribed roots in positive characteristic}\label{sec:images-roots}

\begin{proof}[Proof of \cref{thm:D}(1)]
Let $F$, $p$, $a,b,j$, $A$ and $U$ be as in \cref{thm:D}(1), put $q=p^a$ and $h=p^bj$, so that
$m=q$, $n=qh$ and $q,h\ge1$. By \cref{sec:fields-frobenius} the span $\Rq q$ is closed under the
product, so the restricted product on $\Rq q$ is commutative associative and nilpotent and has the
same powers as $A$. Every element of $U$ lies in $\Rq q$: so does $0$, and
a nonzero $w\in U$ equals $r^q$ for an $r\in A$ given by $\HP mnU$. Regard $U$ as a subspace of
$\Rq q$, of the same dimension.

The subspace $U$ of $\Rq q$ satisfies $\NP hU$. Indeed, let $w\in U$ be nonzero and let $r$ be
its root, $r^q=w$ and $r^n\ne0$. In $\uz A$, $r^n=r^{qh}=(r^q)^h=w^h$, so
$w^h\ne0$.

Next, $h\dim U\le\dim\Rq q$. If $F$ is algebraically closed, then $h=p^bj$ with $1\le j<p$ and
$\chr F=p$, so \cref{thm:A}(1) gives $\BP Fh$, which applies to $\Rq q$ with its restricted product.
Otherwise $j=1$. If $b=0$, then $h=1$ and $\dim U\le\dim\Rq q$ because $U\subseteq\Rq q$. If $b\ge1$,
then $t\mapsto t^p$ is onto $F$, and $\BP F{p^b}$ holds by \cref{thm:A}(3).

Finally $n\dim U=q\,(h\dim U)\le q\dim\Rq q\le\dim A$ by \cref{lem:spanbound}.
\end{proof}

\subsection{A seven-dimensional algebra of squares}\label{sec:images-seven}

Write elements of $F^7$ as $(v,w,d)$ with $v,w\in F^3$ (coordinates $0$ to $2$ and $3$ to $5$)
and $d\in F$ (coordinate $6$), put $\langle v,w\rangle=v_0w_0+v_1w_1+v_2w_2$ and, for
$v,v'\in F^3$,
\begin{gather*}
\Gamma(v,v')=\bigl(v_1v'_2+v_2v'_1,\ v_0v'_2+v_2v'_0+2v_1v'_1,\ v_0v'_1+v_1v'_0+2v_2v'_2\bigr),\\
(v,w,d)(v',w',d')=\bigl(0,\ \Gamma(v,v'),\ \langle v,w'\rangle+\langle v',w\rangle\bigr).
\end{gather*}
For $v=(x,y,z)$ one has $(v,w,0)^2=\bigl(0,\,2(yz,\ xz+y^2,\ xy+z^2),\,2\langle v,w\rangle\bigr)$.
A square root of $(0,2(\alpha,\beta,\gamma),2e)$ therefore comes from a nonzero solution of
\begin{equation*}\tag{$\ast$}
yz=\alpha,\qquad xz+y^2=\beta,\qquad xy+z^2=\gamma
\end{equation*}
followed by a solution $w$ of the linear equation $\langle v,w\rangle=e$. For $r=(v,0,0)$ with
$r^2=(0,2(\alpha,\beta,\gamma),0)$ the cube is $r^3=r\,r^2=(0,0,2(\alpha x+\beta y+\gamma z))$, so a
root with nonzero cube needs in addition the pairing $\alpha x+\beta y+\gamma z$ to be nonzero.
An example with $(m,n)=(2,3)$, $\dim A=5$ and $\dim U=2$ over the complex numbers, so that $5<3\cdot2$, is
formalised in~\cite{McBMc18}.

\begin{proof}[Proof of \cref{thm:B}(1) and \cref{thm:D}(2)]
Let $F$ be algebraically closed with $2_F\ne0$ and take the product above on $A=F^7$.

We first show: for all $\alpha,\beta,\gamma\in F$ there is
$(x,y,z)\ne0$ solving ($\ast$), with $\alpha x+\beta y+\gamma z\ne0$ if
$(\alpha,\beta,\gamma)\ne0$. If $\alpha=\gamma=\beta=0$ take $(1,0,0)$. If $\alpha=\gamma=0\ne\beta$
take $(0,y,0)$ with $y^2=\beta$; then $\beta y=y^3\ne0$. If $\alpha=0\ne\gamma$ take $(\beta/z,0,z)$
with $z^2=\gamma$; then $\gamma z\ne0$. Let $\alpha=1$ first. The cubic $t^3-\beta t^2+\gamma t-1$ has
a root $r$, and over the algebraically closed $F$ its quotient $t^2+(r-\beta)t+\gamma+r(r-\beta)$ by
$t-r$ has a root $s$; with $s'=\beta-r-s$ the cubic factors as $(t-r)(t-s)(t-s')$, so
$\beta=r+s+s'$, $\gamma=rs+rs'+ss'$ and $rss'=1$. One of them,
$t$, satisfies $t^2-2\beta t-\gamma\ne0$. Otherwise each $u\in\{r,s,s'\}$ satisfies
$u^2-2(r+s+s')u-(rs+rs'+ss')=0$; subtracting these relations for two different roots $u\ne u'$,
with $u''$ the third, gives $(u-u')(u+u'+2u'')=0$, so $u+u'+2u''=0$. If $r,s,s'$ are pairwise
distinct, this for $(r,s)$ and for $(r,s')$ gives $s=s'$, which is absurd. If exactly two coincide,
say $u=u'\ne u''$, it gives $u''=-3u$ for the pair $(u,u'')$, and the relation for $u$ becomes $8u^2=0$; if all three
coincide, it becomes $-8u^2=0$. As $8_F=2_F^3\ne0$, then $u=0$, contradicting $rss'=1$. Now
$t\ne0$; take $y$ with $y^2=t$, $z=y^{-1}$ and $x=y(\beta-y^2)$. Then $yz=1$, $xz+y^2=\beta$,
$(xy+z^2-\gamma)t=-(t^3-\beta t^2+\gamma t-1)=0$ and
$y(x+\beta y+\gamma z)=-(t^2-2\beta t-\gamma)\ne0$. For general $\alpha\ne0$ take $\ell$ with
$\ell^2=\alpha$ and a solution $(x,y,z)$ for $(1,\beta/\alpha,\gamma/\alpha)$; then $(\ell x,\ell y,\ell z)$
solves ($\ast$), is nonzero because $\ell y\ne0$, and has pairing
$\ell\alpha(x+(\beta/\alpha)y+(\gamma/\alpha)z)\ne0$.

The product is bilinear and commutative. For $v,v',v''\in F^3$ the form
$\langle v'',\Gamma(v,v')\rangle$ is the sum of the six terms $v_{\sigma(0)}v'_{\sigma(1)}v''_{\sigma(2)}$
over the permutations $\sigma$ of $\{0,1,2\}$ plus $2(v_1v'_1v''_1+v_2v'_2v''_2)$, hence symmetric
in $v,v',v''$. A product of two elements has first component $0$, so $(fg)h$ and $h(fg)$ both equal
$(0,0,\langle h_v,\Gamma(f_v,g_v)\rangle)$, where $f_v$ denotes the first component of $f$; by
commutativity and symmetry $(fg)h=f(gh)$. A product of three elements lies in $0\oplus0\oplus F$,
and every product with such an element is $0$, so $\Zv4$ holds.

Let $W=\{(0,w,d)\}$ and $U=\{(0,w,0)\}\subseteq W$, of dimensions $4$
and $3$. Given $(0,w,d)\in W$, take a nonzero solution $v$ of ($\ast$) for
$(\alpha,\beta,\gamma)=w/2$ and, using a nonzero coordinate of $v$, a $w'\in F^3$ with
$\langle v,w'\rangle=d/2$; then $(v,w',0)^2=(0,w,d)$, so $\IP2W$. Given a nonzero $(0,w,0)\in U$, the
same $v$ gives $r=(v,0,0)$ with $r^2=(0,w,0)$ and $r^3=(0,0,2(\alpha x+\beta y+\gamma z))\ne0$, so
$\HP23U$. Finally $7<2\cdot4$ and $7<3\cdot3$.
\end{proof}

\subsection{Three chains}\label{sec:images-three}

For $n\ge3$ the algebra is built from three chains with generators $X,Y,Z$ of degree one. A root
of the form $xX+yY+tZ+\alpha X^2+\beta Y^2$ has $n$-th power
$x^nX^n+y^nY^n+t^nZ^n+n x^{n-1}\alpha X^{n+1}+ny^{n-1}\beta Y^{n+1}$. Killing
$X^n+Y^n+Z^n$ turns $x^n$ and $y^n$ into the differences $x^n-t^n$ and $y^n-t^n$, and these two
differences must take prescribed values. We tie the degree-one coefficients by
$t=\lambda x+(1-\lambda)y$ for a fixed $\lambda\in F$ with
\begin{equation*}\tag{$\ast\ast$}
\lambda\ne0,\qquad\lambda\ne1,\qquad\lambda^{n-1}\ne\lambda,\qquad
\lambda\zeta+(1-\lambda)\eta\ne1\ \text{ for all }\zeta\ne\eta\text{ with }\zeta^n=\eta^n=1.
\end{equation*}
For every prescribed pair of differences, including $(0,0)$, we choose a nonzero pair $(x,y)$.
This leaves at least one nonzero coefficient, $n_Fx^{n-1}$ or $n_Fy^{n-1}$, in the linear equation
for the correction terms $\alpha X^2+\beta Y^2$, which absorb the last coordinate $X^{n+1}$.

\begin{proof}[Proof of \cref{thm:B}(2)]
Let $F$ be algebraically closed, $n\ge3$ and $n_F\ne0$.

The field $F$ is infinite, and ($\ast\ast$) excludes finitely many
values: $0$, $1$, the roots of the nonzero polynomial $T^{n-1}-T$ (nonzero as $n-1\ne1$), and the
values $(1-\eta)/(\zeta-\eta)$ for the finitely many pairs $\zeta\ne\eta$ of $n$-th roots of unity,
since $\lambda\zeta+(1-\lambda)\eta=1$ means $\lambda(\zeta-\eta)=1-\eta$. Fix $\lambda$ with
($\ast\ast$).

Next we show: for all $a,b\in F$ there are $x,y\in F$, not both $0$, with
$x^n-t^n=a$ and $y^n-t^n=b$, where $t=\lambda x+(1-\lambda)y$. For $a=b=0$ take $x=y=1$. Otherwise
let
\[
f=b(T+1)^n-aT^n+(a-b)(T+\lambda)^n\in F[T].
\]
For $0\le k<n$ its coefficient at $T^k$ is $\binom nk(b+(a-b)\lambda^{n-k})$; at $k=n-1$ and $k=1$
these are $n_F(b+(a-b)\lambda)$ and $n_F(b+(a-b)\lambda^{n-1})$. If $f$ were a nonzero constant,
both would vanish, so, as $n_F\ne0$, $b+(a-b)\lambda=b+(a-b)\lambda^{n-1}=0$ and $(a-b)(\lambda^{n-1}-\lambda)=0$, hence $a=b$ and then $b=0$, a contradiction.
So $f$, being zero or nonconstant, has a root $\tau$. Put $x_0=\tau+1$, $y_0=\tau$, $t_0=\lambda x_0+(1-\lambda)y_0=\tau+\lambda$,
$\delta_1=x_0^n-t_0^n$ and $\delta_2=y_0^n-t_0^n$. Then $b\delta_1-a\delta_2=f(\tau)=0$. Not both of $\delta_1,\delta_2$ vanish: if $t_0=0$,
then $x_0=y_0=0$, impossible as $x_0-y_0=1$; if $t_0\ne0$, then $\zeta=x_0/t_0$ and $\eta=y_0/t_0$
are distinct $n$-th roots of unity with $\lambda\zeta+(1-\lambda)\eta=1$, against ($\ast\ast$).
Hence $(\delta_1,\delta_2)=\kappa(a,b)$ with $\kappa\ne0$. Take $\rho$ with $\rho^n=\kappa^{-1}$; then
$x=\rho x_0$, $y=\rho y_0$ have $t=\rho t_0$, $x^n-t^n=\rho^n\delta_1=a$ and $y^n-t^n=b$, and
$(x,y)\ne0$ since $x_0\ne0$ or $y_0\ne0$.

Let $C=\Chain3{n+1}$ and $X,Y,Z=\ce01,\ce11,\ce21$. By \cref{sec:chains}, $C$ is commutative
associative with $\Zv{n+2}$, $\dim C=3(n+1)$, $\ce kj=\ce k1^j$ for $1\le j\le n+1$, and products
of different chains vanish. The algebra of the proof is $E/I$, where $E\subseteq C$ is spanned by
$X+\lambda Z$, $Y+(1-\lambda)Z$ and the $\ce kj$ with $j\ge2$, and $I$ is spanned by the
homogeneous elements
\[
g_0=X^n+Y^n+Z^n,\qquad g_1=X^{n+1}+\lambda Z^{n+1},\qquad g_2=Y^{n+1}+(1-\lambda)Z^{n+1}
\]
of degrees $n$, $n+1$ and $n+1$. For the computations write $x_{k,j}$ for the coefficient of
$x\in C$ at $\ce kj$; for every $x$,
\[
x\,\ce kn=x_{k,1}\ce k{n+1},\qquad x\,\ce k{n+1}=0,\qquad (xy)_{k,1}=0 .
\]
For $v,w\in F^3$ we have
\begin{equation*}\tag{$\dagger$}
\Bigl(\sum_k(v_k\ce k1+w_k\ce k2)\Bigr)^n=\sum_k\bigl(v_k^n\ce kn+n_Fv_k^{n-1}w_k\ce k{n+1}\bigr).
\end{equation*}
Indeed, in $\uz C$ put $s_k=\ce k1$, so that the $k$-th summand is $s_k(v_k+w_ks_k)$,
$s_ks_l=0$ for $k\ne l$ and $s_k^i=0$ for $i\ge n+2$, a product of at least $n+2$ factors under
$\Zv{n+2}$ (with $x^{a+b}=x^ax^b$ in $\uz C$). Since
$(u+u')^n=u^n+u'^n$ when $uu'=0$, the power is $\sum_ks_k^n(v_k+w_ks_k)^n$, and by the binomial
theorem $s_k^n(v_k+w_ks_k)^n=v_k^ns_k^n+n_Fv_k^{n-1}w_ks_k^{n+1}$, the terms with $s_k^{n+i}$,
$i\ge2$, vanishing.

In coordinates $E=\{x\in C:x_{2,1}=\lambda x_{0,1}+(1-\lambda)x_{1,1}\}$, the kernel of a nonzero
linear form, so $\dim E=3n+2$. Products have no degree-one coordinates, so $E$ is closed under the
product, and the restricted product is commutative associative with $\Zv{n+2}$. In coordinates
\[
g_0=\ce0n+\ce1n+\ce2n,\qquad g_1=\ce0{n+1}+\lambda\ce2{n+1},\qquad
g_2=\ce1{n+1}+(1-\lambda)\ce2{n+1},
\]
which lie in $E$ as $n\ge2$. They are linearly independent, by their coefficients at $\ce0n$,
$\ce0{n+1}$ and $\ce1{n+1}$, so $\dim I=3$. For $x\in E$ the identities above give $xg_1=xg_2=0$ and
$xg_0=x_{0,1}\ce0{n+1}+x_{1,1}\ce1{n+1}+x_{2,1}\ce2{n+1}=x_{0,1}g_1+x_{1,1}g_2$, so $EI\subseteq I$. As the quotient by an ideal inherits the product, $E/I$ carries a
commutative associative product with $\Zv{n+2}$, the quotient map preserves powers, and
$\dim E/I=3n-1$.

Let $W\subseteq E/I$ be spanned by the classes of $\ce0n$, $\ce1n$
and $\ce0{n+1}$. Suppose $\gamma_0\ce0n+\gamma_1\ce1n+\gamma_2\ce0{n+1}=\beta_0g_0+\beta_1g_1+\beta_2g_2$.
The coefficient at $\ce2n$ gives $\beta_0=0$, then those at $\ce0n,\ce1n$ give $\gamma_0=\gamma_1=0$;
the coefficient at $\ce1{n+1}$ gives $\beta_2=0$, that at $\ce2{n+1}$ gives $\lambda\beta_1=0$, so
$\beta_1=0$ as $\lambda\ne0$, and that at $\ce0{n+1}$ gives $\gamma_2=\beta_1=0$. Hence $\dim W=3$.

Let $\gamma\in F^3$; we find a root of the class of
$c=\gamma_0\ce0n+\gamma_1\ce1n+\gamma_2\ce0{n+1}$. Take $x,y$ as above for $(a,b)=(\gamma_0,\gamma_1)$ and
$t=\lambda x+(1-\lambda)y$. Choose $\alpha,\beta\in F$ with
\[
\lambda\bigl(n_Fx^{n-1}\alpha-\gamma_2\bigr)+(1-\lambda)\,n_Fy^{n-1}\beta=0:
\]
if $x\ne0$ take $\beta=0$, $\alpha=\gamma_2/(n_Fx^{n-1})$; if $x=0$, then $y\ne0$ and we take
$\alpha=0$, $\beta=\lambda\gamma_2/(n_F(1-\lambda)y^{n-1})$. The element
$r=xX+yY+tZ+\alpha\ce02+\beta\ce12$ lies in $E$, and ($\dagger$) with $v=(x,y,t)$ and
$w=(\alpha,\beta,0)$, together with $x^n-\gamma_0=y^n-\gamma_1=t^n$, gives
\[
r^n-c=t^ng_0+\bigl(n_Fx^{n-1}\alpha-\gamma_2\bigr)g_1+n_Fy^{n-1}\beta\,g_2
-\Bigl(\lambda\bigl(n_Fx^{n-1}\alpha-\gamma_2\bigr)+(1-\lambda)n_Fy^{n-1}\beta\Bigr)\ce2{n+1},
\]
and the last bracket is $0$. So $r^n-c\in I$, and the class of $r$ is an $n$-th root of the class
of $c$ in $E/I$; this includes $\gamma=0$. Hence $\IP nW$.

Finally, transport along a linear equivalence $E/I\to F^{3n-1}$ keeps commutative associativity,
$\Zv{n+2}$, $\dim W=3$ and $\IP nW$, and $3n-1<3n=n\dim W$.

Now let $F$ be algebraically closed of characteristic zero and $n\ge2$. Then $\BP Fn$ holds by
\cref{thm:A}(1), and there are $k\in\N$, a commutative associative product on $F^k$ and a subspace
$W\subseteq F^k$ satisfying $\Zv{n+2}$, $\IP nW$, $\HP nnW$ and $k<n\dim W$: take $k=7$ and
\cref{thm:B}(1) for $n=2$, where $\Zv4=\Zv{n+2}$, and $k=3n-1$ and \cref{thm:B}(2) for $n\ge3$; in
both cases $\dim F^k=k$, and a nonzero $w\in W$ has a root $r$ with $r^n=w\ne0$, which gives
$\HP nnW$.
\end{proof}

\section{Prime powers in contracted semigroup algebras}\label{sec:spans}


This section defines the contracted semigroup algebra and proves the positive half of \cref{thm:C},
which closes the proofs of \cref{thm:C}(1) and (3) in \cref{sec:words}.

\begin{definition}\label{def:contracted}
A \emph{semigroup with zero} is a set $S$ with an associative multiplication and an element $0$
with $0s=s0=0$ for all $s$; it is commutative if $st=ts$ for all $s,t$, and $s^n$ is the positive
power of \cref{sec:conventions}. For $n\in\N$ and $X\subseteq S$, $\JP nX$ means that $s\mapsto s^n$
is injective on $X$ and $s^n\ne0$ for every nonzero $s\in X$. For a ring $K$, the \emph{contracted
semigroup algebra} $\ctr KS$ is the $K$-module of finitely supported functions $S\setminus\{0\}\to K$.
For $x\in S$, $\lt x\in\ctr KS$ is $0$ if $x=0$ and otherwise the function with value $1$ at $x$ and
$0$ elsewhere. The product of $f,g\in\ctr KS$ is
\[
fg=\sum_{x\in\supp f}\ \sum_{y\in\supp g}f(x)g(y)\lt{xy},
\]
and $f^n$ is the positive power of \cref{sec:conventions} for this product. For a finite
$X\subseteq S$ and $\epsilon\colon S\to\Z$ put $\fsg KX\epsilon=\sum_{x\in X}\epsilon(x)\lt x$, with
$\epsilon(x)$ read in $K$.
\begin{enumerate}[label=(\alph*)]
\item For a field $F$ and $n\in\N$, $\PP Fn$ means: for every commutative semigroup with zero $S$
and every $X\subseteq S$ with $\JP nX$, every nonzero $f$ in the $F$-span of
$\{\lt x:x\in X\}\subseteq\ctr FS$ has $f^n\ne0$.
\item For $n,d\in\N$, $\DP nd$ means: there are a finite commutative semigroup with zero $S$
satisfying $\Zv{n+1}$, a finite $X\subseteq S$ and a map $\epsilon\colon S\to\Z$ such that
$\card X=d$, $0\notin X$, $\JP nX$ and $\epsilon(x)\in\{1,-1\}$ for every $x\in X$, and such that for
every nontrivial ring $K$ one has $\fsg KX\epsilon\ne0$ and $\fsg KX\epsilon^n=0$ in $\ctr KS$.
\end{enumerate}
\end{definition}

The product of \cref{def:contracted} is $K$-bilinear and associative, and commutative if $S$ is;
one has $\lt x\lt y=\lt{xy}$ and $\lt x^n=\lt{x^n}$ for $n\in\N$, the elements $\lt x$ span
$\ctr KS$, and $\Zv k$ in $S$ implies $\Zv k$ in $\ctr KS$. For a ring homomorphism
$\varphi\colon K\to L$, applying $\varphi$ to all values gives an additive map
$\varphi_*\colon\ctr KS\to\ctr LS$ with $\varphi_*(cf)=\varphi(c)\varphi_*(f)$, $\varphi_*\lt x=\lt x$,
$\varphi_*(fg)=\varphi_*(f)\varphi_*(g)$ and $\varphi_*(f^n)=\varphi_*(f)^n$, which is injective if
$\varphi$ is.

\begin{lemma}\label{lem:frobletters}
Let $p$ be a prime, $a\in\N$ and $q=p^a$.
\begin{enumerate}[label=(\roman*)]
\item Let $K$ be a ring of characteristic $p$, $S$ a commutative semigroup with zero, $X\subseteq S$ a finite set with $\JP qX$,
$c\colon S\to K$ a map and $j\in X$ with $j\ne0$ and $c(j)^q\ne0$. Then
$\bigl(\sum_{x\in X}c(x)\lt x\bigr)^q\ne0$ in $\ctr KS$.
\item For every field $F$ of characteristic $p$, $\PP Fq$ holds.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The product on $\ctr KS$ is commutative associative and $K$ has characteristic $p$, so
$q$-th powers are additive on $\ctr KS$ (\cref{sec:fields-frobenius}). With
$(c\lt x)^q=c^q\lt x^q=c^q\lt{x^q}$ this gives
\[
\Bigl(\sum_{x\in X}c(x)\lt x\Bigr)^q=\sum_{x\in X}c(x)^q\lt{x^q}.
\]
By $\JP qX$, $j^q\ne0$ and no other $x\in X$ has $x^q=j^q$, so the right side has the value
$c(j)^q\ne0$ at $j^q$.
(ii) A nonzero $f$ in the span is $\sum_{x\in s}c(x)\lt x$ with $s\subseteq X$ finite and all
$c(x)\ne0$; as $\lt0=0$, some $j\in s$ is nonzero, and (i) applies to $s$.
\end{proof}

Bergman \cite[Corollary~10 and the remark after it, p.~5]{Bergman2014} combines the additivity of
$p$-th powers with his Lemma~3 to show that $\card{X^i\setminus\{0\}}\ge\card{X\setminus\{0\}}$
for $1\le i\le p$, where $X^i$ is the set of products of $i$ elements of $X$, for a finite subset $X$
of a commutative semigroup with zero on which the $p$-th power map is one-to-one and takes no
nonzero element to $0$; he notes that the argument works for powers of $p$, and his Question~11
asks for the inequality with an arbitrary exponent.

\begin{proposition}\label{prop:residue}
Let $F$ be a field of characteristic zero. Then $\PP F{p^a}$ holds for every prime $p$ and every
$a\in\N$. In particular $\PP F1$ holds.
\end{proposition}

\begin{proof}
First we choose a valuation ring in which $p$ is not a unit. Let $Z\cong\Z$ be the prime subring of
$F$ and $I=pZ$, a proper prime ideal of $Z$ since $\Z\to F$ is injective. There is a valuation subring $B\subseteq F$ containing $Z$ whose nonunits contain $I$
(this is the valuation domination theorem \cite[Lemma~10.50.2, Tag~00IA]{Stacks}, applied to the
localisation of $Z$ at $I$). With the multiplicative valuation $v$ of $B$, so that
$B=\{x:v(x)\le1\}$, we have $v(p)<1$, that is, $p$ lies in the maximal ideal of the local ring $B$.
Let $k$ be its residue field and $\rho\colon B\to k$ the residue map. Then $\rho(p)=0$, and since $p$
is prime, $k$ has characteristic $p$.

Next we normalise. Put $q=p^a\ge1$, let $S$ be a commutative semigroup with zero and
$X\subseteq S$ with $\JP qX$, and let $f\ne0$ lie in the span of the $\lt x$, $x\in X$; suppose
$f^q=0$. As in the proof of \cref{lem:frobletters}(ii), $f=\sum_{x\in s}c(x)\lt x$ with
$s\subseteq X$ finite, $c(x)\ne0$ for $x\in s$, $\JP qs$, and $s$ contains a nonzero element. Among
the nonzero $x\in s$ choose $j$ with $v(c(j))$ maximal. Then $v(c(x)/c(j))\le1$, that is
$c(x)/c(j)\in B$, for every nonzero $x\in s$. Define $b\colon S\to B$ by $b(x)=c(x)/c(j)$ for nonzero
$x\in s$ and $b(x)=0$ otherwise, so that $b(j)=1$, and put $g=\sum_{x\in s}b(x)\lt x\in\ctr BS$.

Now we lift the equation. Let $\iota\colon B\to F$ be the inclusion. By the properties of $\iota_*$
stated after \cref{def:contracted}, $\iota_*(g)=\sum_{x\in s}\iota(b(x))\lt x=c(j)^{-1}f$, where the
terms with $x=0$ vanish on both sides because $\lt0=0$, and with $(cf)^q=c^qf^q$,
\[
\iota_*(g^q)=\iota_*(g)^q=c(j)^{-q}f^q=0;
\]
as $\iota_*$ is injective, $g^q=0$ in $\ctr BS$.

Finally we reduce. Applying $\rho_*$ gives $\rho_*(g)^q=\rho_*(g^q)=0$ in $\ctr kS$, where
$\rho_*(g)=\sum_{x\in s}\rho(b(x))\lt x$. The coefficient at the nonzero letter $j\in s$ is
$\rho(b(j))=1$ and $1^q\ne0$ in $k$. Since $k$ has characteristic $p$ and $\JP qs$ holds, this
contradicts \cref{lem:frobletters}(i). Hence $f^q\ne0$. The case $p=2$, $a=0$ gives $\PP F1$.
\end{proof}

\section{Cancellation in top degree}\label{sec:words}

This section proves \cref{thm:C}(1) to (3). In $(\sum_gc_g\lt{l_g})^n$ a pure word $l_x^n$
contributes $c_x^n$ and a mixed word $l_x^{n-i}l_y^i$, $x\ne y$, contributes
$\binom ni c_x^{n-i}c_y^i$, which is $(-1)^i\binom ni c_x^n$ if $c_y=-c_x=\pm1$. If the semigroup
identifies words of degree $n$ only within prescribed classes, one for each pure power, the power
vanishes once every class cancels. A word serves only one class: at $i=n/2$ the word
$l_x^{n/2}l_y^{n/2}$ placed in the class of $l_x^n$ is the word that the class of $l_y^n$ would
claim with the roles reversed. The bounds of \cref{lem:alternating} let shifts of a residue tell the
mixed words apart and exclude this reversal.

\subsection{Words of top degree}\label{sec:words-classes}

Let $G$ be a finite set. For $\alpha\in\N^G$ put $\deg\alpha=\sum_g\alpha_g$ and
$\binom{\deg\alpha}{\alpha}=(\deg\alpha)!/\prod_g\alpha_g!$, and let $e_g\in\N^G$ be the unit
vectors. For $n\in\N$ and a map $o\colon\N^G\to G\sqcup\{\ast\}$ let $W=W(G,n,o)$ be the set
consisting of $0$, of the vectors $\alpha$ with $0<\deg\alpha<n$, and of symbols $t_x$, $x\in G$.
For $\gamma\in\N^G$ let $\kappa(\gamma)=\gamma$ if $0<\deg\gamma<n$, $\kappa(\gamma)=t_{o(\gamma)}$ if
$\deg\gamma=n$ and $o(\gamma)\in G$, and $\kappa(\gamma)=0$ otherwise. On $W$ put
$\alpha\beta=\kappa(\alpha+\beta)$ for vectors $\alpha,\beta$, and let every other product be $0$.
For finite sets $C_x\subseteq\N^G$, $x\in G$, that are \emph{disjoint} ($\alpha\in C_x\cap C_y$
implies $x=y$), let $o_C(\gamma)=x$ for $\gamma\in C_x$ and $o_C(\gamma)=\ast$ for $\gamma$ in no
$C_x$. For $n\ge2$ the \emph{letters} are $l_g=e_g\in W$.

\begin{lemma}\label{lem:words}
Let $G$ be a finite set in the fixed universe of \cref{sec:conventions} and $n\in\N$.
\begin{enumerate}[label=(\roman*)]
\item For every $o$, $W(G,n,o)$ is a finite commutative semigroup with zero, and
$\kappa(\alpha)\kappa(\beta)=\kappa(\alpha+\beta)$ if $\deg\alpha,\deg\beta>0$. If $n\ge1$, it
satisfies $\Zv{n+1}$. If $n\ge2$, then $g\mapsto l_g$ is injective and $l_g\ne0$. If moreover
$(C_x)$ is disjoint and $ne_x\in C_x$ for every $x$, then in $W(G,n,o_C)$ one has $l_g^n=t_g$ for
every $g$, and $L=\{l_g:g\in G\}$ satisfies $\JP nL$.
\item Let $n\ge2$, let $(C_x)$ be disjoint with $\deg\alpha=n$ for all $\alpha\in C_x$ and all $x$,
let $K$ be a ring and $c\colon G\to K$. Then in $\ctr K{W(G,n,o_C)}$
\[
\Bigl(\sum_{g\in G}c_g\lt{l_g}\Bigr)^n=\sum_{x\in G}\Bigl(\sum_{\alpha\in C_x}
\binom n\alpha\prod_{g\in G}c_g^{\alpha_g}\Bigr)\lt{t_x}.
\]
Hence this power is $0$ if every inner sum vanishes, and $\sum_gc_g\lt{l_g}\ne0$ if $K$ is
nontrivial and $c_g\ne0$ for some $g$.
\item Let $G$ be nonempty, $n\ge2$, $(C_x)$ as in (ii) with $ne_x\in C_x$ for every $x$, and
$\sigma\colon G\to\Z$ with $\sigma_g\in\{1,-1\}$. If
$\sum_{\alpha\in C_x}\binom n\alpha\prod_g\sigma_g^{\alpha_g}=0$ in $\Z$ for every $x\in G$, then
$\DP n{\card G}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The identity is the definition if $\deg\alpha,\deg\beta<n$; otherwise both sides are $0$. Both
associations of three vectors equal $\kappa(\alpha+\beta+\gamma)$, other triples give $0$, and
commutativity follows from that of addition. With length $\deg\alpha$ for vectors, $n$ for symbols
and $0$ for $0$, lengths of nonzero products add and lie in $[1,n]$, which gives $\Zv{n+1}$.
Vectors of degree below $n$ have coordinates below $n$, so $W$ is finite, and letters are distinct
nonzero vectors. By induction $l_g^k=\kappa(ke_g)$ for $k\ge1$, so $l_g^n=t_g$ by disjointness,
and distinct nonzero symbols give $\JP nL$.

(ii) The embedding $f\mapsto(0,f)$ of $\ctr KW$ into the unitisation of \cref{sec:conventions} is
injective, additive and multiplicative and preserves positive powers, and the unitisation is a
commutative ring because the product of \cref{def:contracted} is commutative associative. The
multinomial theorem there writes $(\sum_gc_g\lt{l_g})^n$ as the sum over $\deg\alpha=n$ of
$\binom n\alpha\prod_gc_g^{\alpha_g}\prod_g\lt{l_g}^{\alpha_g}$, the factors with $\alpha_g=0$ being
$1$. For $\alpha_g>0$, $\lt{l_g}^{\alpha_g}=\lt{\kappa(\alpha_ge_g)}$ by (i), and for
$\deg\alpha>0$ multiplying over the $g$ with $\alpha_g>0$ gives $\lt{\kappa(\alpha)}$ by the identity of (i). For $\deg\alpha=n$,
$\kappa(\alpha)=t_x$ if $\alpha\in C_x$, with $x$ unique by disjointness, and $\lt{\kappa(\alpha)}=0$
otherwise; grouping by $x$ gives the display. If $K$ is nontrivial, the coordinate of
$\sum_hc_h\lt{l_h}$ at $l_g$ is $c_g$, since the letters are distinct.

(iii) Put $S=W(G,n,o_C)$, $X=L$ and $\epsilon(s)=\sigma_g$ if $s=l_g$, which is well defined by
injectivity, and $\epsilon(s)=0$ otherwise. Then $\card X=\card G$, $0\notin X$, $\JP nX$, and $S$
is finite, commutative and satisfies $\Zv{n+1}$ by (i). For every ring $K$,
$\fsg KX\epsilon=\sum_g\sigma_g\lt{l_g}$. Reading the integral identities in $K$ makes every inner
sum of (ii) vanish, so $\fsg KX\epsilon^n=0$; if $K$ is nontrivial then $\sigma_g=\pm1\ne0$ in $K$
for some $g\in G$, so $\fsg KX\epsilon\ne0$ by (ii). As $S$, $X$ and $\epsilon$ do not depend on
$K$, this is $\DP n{\card G}$.
\end{proof}

The inner sums are evaluated with two facts: for distinct $a,b\in G$, $k,l\in\N$ and
$\alpha=ke_a+le_b$ one has $\binom{k+l}{\alpha}=\binom{k+l}k$ and
$\prod_gs_g^{\alpha_g}=s_a^ks_b^l$ for every $s\colon G\to M$ into a commutative monoid $M$, and for
$\alpha=ke_a$ these are $1$ and $s_a^k$; both follow from
$\prod_g\alpha_g!\cdot\binom{\deg\alpha}{\alpha}=(\deg\alpha)!$ and the nonzero coordinates of
$\alpha$.

\subsection{A bounded alternating identity}\label{sec:words-alternating}

\begin{lemma}\label{lem:alternating}
Let $n>1$ be an integer that is not a prime power, put $m=\lfloor n/2\rfloor$ and $B_k=\binom nk$.
There is $a\colon\N\to\N$ with $a_k<n$ for $1\le k<m$, $a_m<m$ and
\[
1+\sum_{k=1}^m(-1)^ka_kB_k=0\quad\text{in }\Z .
\]
\end{lemma}

\begin{proof}
The primes $2$ and $3$ are prime powers, so $n\ge4$ and $m\ge1$. For $1\le i\le m$ let
$d_i=\gcd(B_i,\dots,B_m)$, so that $d_m=B_m$ and $d_i=\gcd(B_i,d_{i+1})$ for $i<m$.

Step 1: $d_1=1$. For $m<k\le n-1$ we have $1\le n-k\le m$ and $B_k=B_{n-k}$, so $d_1$ divides
$B_k$ for all $1\le k\le n-1$. Suppose that a prime $\ell$ divides all these $B_k$. Then $\ell$
divides $B_1=n$; write $n=\ell^bh$ with $b\ge1$ and $\ell\nmid h$. If $h\ge2$, then $\ell^b\le n-1$,
and Lucas's theorem gives $B_{\ell^b}\equiv\binom h1=h\pmod\ell$, so $\ell\mid h$, a contradiction.
Hence $n=\ell^b$, contrary to the hypothesis, and the greatest common divisor of $B_1,\dots,B_{n-1}$,
hence $d_1$, is $1$.

Step 2. Let $u,L\ge1$ be coprime and $r\in\N$. Then there is $a\in\N$ with $r\le au$,
$L\mid au-r$ and $au-r<Lu$. Indeed, as $u$ is invertible modulo $L$ there is $a_0<L$ with
$a_0u\equiv r\pmod L$; let $t$ be least with $r\le(a_0+Lt)u$ and $a=a_0+Lt$. Then $L\mid au-r$, and
$au-r<Lu$ follows from $a_0u<Lu$ if $t=0$ and from $(a_0+L(t-1))u<r$ if $t>0$.

Step 3. We show by downward induction on $i\in\{1,\dots,m\}$: if $d_i\mid r$ and
$0\le r<iB_i$, there are $a_i,\dots,a_m\in\N$ with $a_k<n$ for $i\le k<m$, $a_m<m$ and
$r=\sum_{k=i}^m(-1)^{k-i}a_kB_k$. For $i=m$ write $r=qB_m$; then $q<m$ and $a_m=q$. Let $i<m$.
Write $B_i=d_iu$ and $d_{i+1}=d_iL$; then $\gcd(u,L)=1$ since $d_i=\gcd(B_i,d_{i+1})$. From
$(i+1)B_{i+1}=(n-i)B_i$ and $d_{i+1}\mid B_{i+1}$ we get $d_iL\mid d_iu(n-i)$, hence $L\mid n-i$ and
$L\le n-i$. Write $r=d_ir'$ and take $a$ from Step 2 for $u,L,r'$. Then
\[
R=aB_i-r=d_i(au-r')\ge0,\qquad d_{i+1}=d_iL\mid R,\qquad R<d_iLu=LB_i\le(n-i)B_i=(i+1)B_{i+1}.
\]
Moreover $aB_i=R+r<(L+i)B_i$, so $a<i+L\le n$. The induction hypothesis at $i+1$ gives
$R=\sum_{k=i+1}^m(-1)^{k-i-1}a_kB_k$ with the stated bounds, and with $a_i=a$ we obtain
$r=aB_i-R=\sum_{k=i}^m(-1)^{k-i}a_kB_k$.

Step 4. Take $i=1$ and $r=1$: $d_1=1$ divides $1$, and $1<n=1\cdot B_1$. Step 3 gives
$1=\sum_{k=1}^m(-1)^{k-1}a_kB_k$, which is the claim.
\end{proof}

\subsection{Signed classes}\label{sec:words-signed}

Both constructions use the following comparison of vectors with two positive coordinates. Let
$x\ne z$, $y\ne w$ in $G$ and $k,l,k',l'\ge1$. If $ke_x+le_z=k'e_y+l'e_w$, then either $x=y$, $z=w$,
$k=k'$, $l=l'$, or $x=w$, $z=y$, $k=l'$, $l=k'$; and no vector $Ne_x$, $N\in\N$, equals
$k'e_y+l'e_w$. Both follow by comparing the coordinates at $x$, $z$, $y$ and $w$.

\begin{proof}[Proof of \cref{thm:C}(2)]
Let $n>1$ not be a prime power, $m=\lfloor n/2\rfloor$, and take $a$ from \cref{lem:alternating}.
Every $1\le i\le m$ and $1\le j\le a_i$ satisfy $j<n$, and $j<m$ if $i=m$. Let
$G=\{1,-1\}\times\Z/n\Z$, so $\card G=2n$, and $\sigma_{(s,b)}=s$. For $x=(s,b)\in G$ and $j\in\N$
put $x^{(j)}=(-s,b+j)\ne x$, let $w_{x,i,j}=(n-i)e_x+ie_{x^{(j)}}$, and
\[
C_x=\{ne_x\}\cup\{w_{x,i,j}:1\le i\le m,\ 1\le j\le a_i\}.
\]
All elements of $C_x$ have degree $n$, and $n-i,i\ge1$.

On the index set $1\le i\le m$, $1\le j\le a_i$, the map $(i,j)\mapsto w_{x,i,j}$ is injective: by
the comparison, $w_{x,i,j}=w_{x,i',j'}$ forces
$i=i'$ and $x^{(j)}=x^{(j')}$, so $j\equiv j'\pmod n$ and $j=j'$; the reversed case would give
$x=x^{(j')}$. The family $(C_x)$ is disjoint. Pure vectors $ne_x=ne_y$ force $x=y$, and pure vectors
are not mixed. If $w_{x,i,j}=w_{y,i',j'}$ with $x\ne y$, the comparison leaves the reversed case
$x=y^{(j')}$, $y=x^{(j)}$, $n-i=i'$, $i=n-i'$. As $i,i'\le m\le n/2$, this forces $n=2m$ and
$i=i'=m$, hence $j,j'<m$. The second coordinates give $b_x=b_y+j'$ and $b_y=b_x+j$, so
$j+j'\equiv0\pmod n$ with $0<j+j'<2m=n$, a contradiction.

By the two facts after \cref{lem:words}, with $\sigma_{x^{(j)}}=-\sigma_x$, the pure vector contributes
$\sigma_x^n$ and $w_{x,i,j}$ contributes
$\binom n{n-i}\sigma_x^{n-i}(-\sigma_x)^i=(-1)^iB_i\sigma_x^n$. Summing over $j$,
\[
\sum_{\alpha\in C_x}\binom n\alpha\prod_g\sigma_g^{\alpha_g}=\sigma_x^n\Bigl(1+\sum_{i=1}^m(-1)^ia_iB_i\Bigr)=0 .
\]
\Cref{lem:words}(iii) gives $\DP n{2n}$.
\end{proof}

\begin{proof}[Proof of \cref{thm:C}(1)]
Let $F$ have characteristic zero and $n>0$. If $n=1$, then $\PP Fn$ is \cref{prop:residue} with
$p=2$ and $a=0$; if $n=\ell^b$ with $\ell$ prime, it is \cref{prop:residue} with $p=\ell$, $a=b$.
Conversely, let $n\ne1$ not be a prime power. Then $n>1$, and \cref{thm:C}(2) gives $S$, $X$ and
$\epsilon$ as in $\DP n{2n}$. Take $K=F$: the vector $f=\fsg FX\epsilon$ lies in the span of
$\{\lt x:x\in X\}$, $\JP nX$ holds, $f\ne0$ and $f^n=0$, so $\PP Fn$ fails.
\end{proof}

\subsection{Cyclic classes}\label{sec:words-cyclic}

Bergman \cite[Example~14, p.~6]{Bergman2014} gives an example of failure over algebraically
closed fields of characteristic $p$ for exponents $n>p$ with $p\nmid n$. Here all coefficients
are $1$.

\begin{proof}[Proof of \cref{thm:C}(3)]
Let $F$ have characteristic $p$, $p$ prime, and $n>0$. If $n=p^a$, then $\PP Fn$ holds by
\cref{lem:frobletters}. Let $n$ not be a power of $p$. Let $q=p^a$ be the largest power of $p$
dividing $n$ and $n=qm$; then $p\nmid m$, $m\ne1$, so $m\ge2$ and $1\le q<n$.

First, $\binom{p^am}{p^a}\equiv m\pmod p$ for all $a\in\N$. For $a=0$ this is $\binom m1=m$. By
Lucas's congruence $\binom uv\equiv\binom{u\bmod p}{v\bmod p}\binom{\lfloor u/p\rfloor}{\lfloor v/p\rfloor}
\pmod p$ with $u=p^{a+1}m$ and $v=p^{a+1}$, the first factor is $\binom00=1$ and the second is
$\binom{p^am}{p^a}$, so induction applies. Hence $p\nmid\binom nq$. Let $j\in\{1,\dots,p-1\}$ with
$j\binom nq\equiv-1\pmod p$, which exists as $p\nmid\binom nq$. Then $1+j\binom nq\equiv0\pmod p$,
so $1+j\binom nq=0$ in $F$.

Let $N=2p-1>2j$ and $G=\Z/N\Z$. For $1\le s\le j$ we have
$x+s\ne x$ in $G$. Put
\[
C_x=\{ne_x\}\cup\{(n-q)e_x+qe_{x+s}:1\le s\le j\},
\]
a set of vectors of degree $n$ with $n-q,q\ge1$. By the comparison of \cref{sec:words-signed},
equal mixed vectors for the same $x$ have $x+s=x+s'$, so $s=s'$, the reversed case giving
$x=x+s'$. If mixed vectors for $x\ne y$ coincide, the reversed case gives $x=y+s'$ and $y=x+s$, so
$s+s'\equiv0\pmod N$ with $0<s+s'\le2j<N$; with the pure vectors as in \cref{sec:words-signed}, the
family is disjoint. By the two facts after \cref{lem:words}, each mixed vector contributes
$\binom n{n-q}=\binom nq$, so the inner sum of \cref{lem:words}(ii) for $C_x$ is
$1+j\binom nq=0$ in $F$.

Let $S=W(G,n,o_C)$ and $X=L$. By \cref{lem:words}(i), $S$ is a finite commutative semigroup with
zero satisfying $\Zv{n+1}$, $\card X=2p-1$, $0\notin X$ and $\JP nX$. By \cref{lem:words}(ii) with
$K=F$ and $c\equiv1$, $\sum_{x\in X}\lt x\ne0$ and $(\sum_{x\in X}\lt x)^n=0$. This is the second
assertion, and since $\sum_{x\in X}\lt x$ lies in the span of
$\{\lt x:x\in X\}$, $\PP Fn$ fails.
\end{proof}

\subsection{Finite tests}\label{sec:words-finite}

\begin{proof}[Proof of \cref{cor:finitetests}]
The forward implications are specialisations. Conversely, if $P_{\mathrm{fin}}(F,n)$ holds and
$f\ne0$ lies in the span of $\{\lt x:x\in X\}$ with $\JP nX$, then $f$ lies in the span of
$\{\lt x:x\in s\}$ for a finite $s\subseteq X$ with $\JP ns$, so $f^n\ne0$; and if $\PP Fn$ fails,
then by \cref{thm:C}(1) and (3) the witness of \cref{thm:C}(2) at $K=F$ when $\chr F=0$, or the
example of \cref{thm:C}(3) when $\chr F=p>0$, gives a finite $S$ with $\Zv{n+1}$ and a finite $X$
with $0\notin X$ and $\JP nX$ whose span contains a nonzero $f$ with $f^n=0$, so
$P_{\mathrm{nil}}(F,n)$ fails.
\end{proof}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{The least number of signed letters at six}\label{sec:sixth}


\subsection{Four letters}\label{sec:sixth-four}

\begin{proof}[Proof of \cref{thm:C}(4)]
Apply \cref{lem:words}(iii) with $n=6$ to an index set $G=\{a,b,c,d\}$ of four indices (not elements
of the semigroup), with signs $\sigma_a=\sigma_b=\sigma_c=1$ and
$\sigma_d=-1$. Write $\alpha\in\N^G$ as the monomial $\prod_gg^{\alpha_g}$, and for
$x\in\{a,b,c\}$ let $x'$ and $x''$ be the successor and the predecessor of $x$ in the cycle
$a\to b\to c\to a$. The classes, with their sums
$\sum_{\alpha\in C_x}\bigl(6!/\prod_g\alpha_g!\bigr)\prod_g\sigma_g^{\alpha_g}$ over $\Z$, are
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
class & vectors & sum\\
\midrule
$C_x$, $x\in\{a,b,c\}$ & $x^6,\ x^4(x')^2,\ x^4(x'')^2,\ x^4d^2,\ x^5d,\ x^3(x')^3,\ x^3(x')^2d$ & $1+45-6+20-60=0$\\
$C_d$ & $d^6,\ d^4a^2,\ d^4b^2,\ d^4c^2,\ d^5a,\ d^3a^3,\ d^3b^3$ & $1+45-6-40=0$\\
\bottomrule
\end{tabular}
\end{center}
Every vector has degree $6$, $x^6\in C_x$, and the classes are pairwise disjoint: a letter of exponent at least
$4$ is the index of the class; the only words with three letters are the $x^3(x')^2d$, recovered from
the exponent $3$; the words $a^3b^3$, $b^3c^3$, $c^3a^3$ lie in $C_a,C_b,C_c$, so each pair of
positive letters occurs once among the words of type $(3,3)$, oriented along the cycle; and $d^3a^3$, $d^3b^3$ occur only in $C_d$.
Hence \cref{lem:words}(iii) gives $\DP64$.
\end{proof}

\subsection{The lower bound}\label{sec:sixth-lower}

\begin{proof}[Proof of \cref{thm:C}(5)]
Let $F,S,X,\epsilon$ be as in \cref{thm:C}(5), $d=\card X$, and suppose $d<4$. Write
$f_K=\fsg KX\epsilon$; a ring homomorphism $\varphi\colon K\to L$ gives $\varphi_*f_K=f_L$ and
$\varphi_*(f_K^6)=f_L^6$ (the properties of $\varphi_*$ after \cref{def:contracted}). As $\Z\to F$ is injective, $f_\Z^6=0$, and
then $f_{\Z/3}^6=0$.

First we compute modulo $3$. Over $K=\Z/3$ the product on $\ctr KS$ is commutative associative,
so cubes are additive on $\ctr KS$ (\cref{sec:fields-frobenius}) and the cube of a sum over $X$ is the sum of the cubes. With $(e[x])^3=e^3[x^3]$ and $e^3=e$ for $e=\pm1$ in $\Z/3$ this gives $f^3=\sum_{x\in X}\epsilon(x)[x^3]$ for $f=f_{\Z/3}$, and with $f^6=(f^3)^2$ and $[y^3][z^3]=[y^3z^3]$,
\[
f_{\Z/3}^6=\sum_{(y,z)\in X\times X}\epsilon(y)\epsilon(z)\,[y^3z^3].
\]
Let $x\in X$. Then $x\ne0$, so $x^6\ne0$ by $\JP6X$. The coefficient of $\sum_i c_i[s_i]$ at a
nonzero $t$ is the sum of the $c_i$ with $s_i=t$. A diagonal pair with $y^3y^3=y^6=x^6$ has $y=x$ by
injectivity and contributes $\epsilon(x)^2=1$. Comparing coefficients at $x^6$ gives
\[
1+\sum_{(y,z)\in A_x}\epsilon(y)\epsilon(z)\equiv0\pmod3,\qquad
A_x=\{(y,z)\in X\times X:\ y\ne z,\ y^3z^3=x^6\}.
\]

Next we count reversed pairs. The congruence excludes $A_x=\emptyset$. As $S$ is commutative,
$A_x$ contains with $(y,z)$ the pair $(z,y)\ne(y,z)$; hence $\card{A_x}\ge2$. For $x\ne x'$
in $X$ the sets $A_x,A_{x'}$ are disjoint, since a common pair would give $x^6=y^3z^3=x'^6$, contrary to $\JP6X$. As the $A_x$ consist of pairs of distinct elements, of which there are $d^2-d$,
$2d\le\sum_{x\in X}\card{A_x}\le d^2-d$.
As $f_F\ne0$, $X$ is not empty, so $d>0$ and $2\le d-1$; with $d<4$ we get $d=3$. Three summands of at least $2$ with sum at most $6$ give $\card{A_x}=2$ for all $x$, and the $A_x$ cover
all $6$ pairs of distinct elements. For such a pair $(y,z)$ take $x$ with $(y,z)\in A_x$; then $A_x=\{(y,z),(z,y)\}$ and
$1+2\epsilon(y)\epsilon(z)\equiv0\pmod3$, which fails for $\epsilon(y)\epsilon(z)=-1$. Hence
$\epsilon(y)=\epsilon(z)$, and all signs on $X$ equal $e=\epsilon(x_0)$ for a fixed $x_0\in X$.

Finally we use positivity over $\Z$. Now $f_\Z=e\,g$ with $g=\sum_{x\in X}[x]\in\ctr\Z S$, and
$0=f_\Z^6=e^6g^6=g^6$ as $(cf)^6=c^6f^6$. The coefficient of $hh'$ at $t\ne0$ is the sum of the
$h(s)h'(s')$ with $ss'=t$; so if $h,h'$ have nonnegative coefficients, so has $hh'$, with coefficient
at least $h(s)h'(s')$ at $ss'\ne0$. By induction on $k\ge1$, $g^k$ has nonnegative coefficients and,
if $x_0^k\ne0$, coefficient at least $1$ at $x_0^k$, the contribution of the pure word: $g(x_0)=1$,
and $x_0^{k+1}=x_0x_0^k\ne0$ forces $x_0^k\ne0$ and gives the coefficient
$g^{k+1}(x_0^{k+1})\ge g(x_0)g^k(x_0^k)\ge1$. As $x_0^6\ne0$ by $\JP6X$, $g^6\ne0$, a contradiction.
Hence $d\ge4$.
\end{proof}

\begin{corollary}\label{cor:signedminimum}
Let $F$ be a field of characteristic zero. Then $4$ is the least element of each of the following
sets of natural numbers $d$.
\begin{enumerate}[label=(\alph*)]
\item The $d$ for which there are a commutative semigroup with zero $S$, a finite $X\subseteq S$ and
$\epsilon\colon S\to\Z$ with $\card X=d$, $0\notin X$, $\JP6X$, $\epsilon(x)\in\{1,-1\}$ for every
$x\in X$, $\fsg FX\epsilon\ne0$ and $\fsg FX\epsilon^6=0$ in $\ctr FS$.
\item The $d$ for which there are such $S,X,\epsilon$ with $S$ finite and satisfying $\Zv7$.
\item The $d$ with $\DP6d$.
\end{enumerate}
\end{corollary}

\begin{proof}
The witness of $\DP64$ in \cref{thm:C}(4) has $S$ finite with $\Zv7$; with $K=F$ it puts $4$ in (a)
and (b), and $4$ lies in (c). Elements of (a) and (b)
are at least $4$ by \cref{thm:C}(5). A witness of $\DP6d$, read with $K=\Q$, satisfies the
hypotheses of \cref{thm:C}(5) over $\Q$, so $d\ge4$.
\end{proof}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. For \cref{thm:A,thm:B,thm:D,thm:C} they are declarations of batch \texttt{B0166} of
\cite{clarelab2026math} at commit \texttt{\StrLeft{\rev}{8}} and their restatements in the Lake
project \texttt{papers/P0056/lean} of \cite{li2026math}; for
\cref{cor:sharp,cor:rootsharp,cor:fieldobstruction,cor:powerkernel,cor:finitetests,cor:signedminimum,lem:translation,lem:ranks} they are
declarations of that Lake project together with the declarations of batch \texttt{B0166} from which
they are proved; for all other numbered statements they are declarations of batch \texttt{B0166}.
Where a row names a file of Mathlib, a path such as
\path{Mathlib/LinearAlgebra/Dimension/Constructions.lean} denotes that file of Mathlib at the commit
\texttt{fc4f59e5} recorded in \path{papers/P0056/lean/lake-manifest.json}, and the names in it are
full names.

A path such as \texttt{B0166/Statements/Main.lean} denotes the file
\path{batches/B0166/B0166/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\rev}}, the commit of the tag
\texttt{B0166}, and the names in it are relative to the namespace \texttt{B0166}. A path such as
\texttt{P0056/Theorems.lean} denotes the file \path{papers/P0056/lean/P0056/Theorems.lean} of
\cite{li2026math}, and the names in it are relative to the namespace \texttt{P0056}. Batch
\texttt{B0166} contains no copies of modules of other batches and no libraries of other authors;
its only external requirement is Mathlib.

\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{thm:A}] \path{Statements.PowerSubspaceDimension}, \path{PowerSubspaceInequality}, \path{NonzeroPowers}, \path{ProductsVanish}, \path{IsAssociativeProduct}, \path{IsCommAssocProduct}, \path{power_subspace_dimension}, \path{R0413}, \path{thm_power_subspace_dimension}, \path{thm_source_bound}, \path{thm_short_length}, \path{thm_perfect_field}, \path{thm_missing_root}, in \path{B0166/Statements/Main.lean}, \path{B0166/Main.lean}, \path{B0166/Verify.lean}, \path{P0056/Theorems.lean}
\item[\cref{thm:B}] \path{Statements.PowerSpacesAboveBound}, \path{ConsistsOfPowers}, \path{power_spaces_above_bound}, \path{R0414}, \path{thm_power_spaces_above_bound}, \path{thm_target_seven}, \path{thm_target_three}, in \path{B0166/Statements/Main.lean}, \path{B0166/Main.lean}, \path{B0166/Verify.lean}, \path{P0056/Theorems.lean}
\item[\cref{thm:D}] \path{Statements.RootSubspaceDimension}, \path{HasRootsWithNonzeroPower}, \path{IsNilpotentProduct}, \path{root_subspace_dimension}, \path{R0415}, \path{thm_root_subspace_dimension}, \path{thm_root_bound}, \path{thm_root_seven}, in \path{B0166/Statements/Main.lean}, \path{B0166/Main.lean}, \path{B0166/Verify.lean}, \path{P0056/Theorems.lean}
\item[\cref{thm:C}] \path{Statements.SemigroupSpanPowers}, \path{SpanPowersNonzero}, \path{SignedZeroPowerExample}, \path{InjectivePowers}, \path{contractedOf}, \path{contractedPow}, \path{signedSum}, \path{semigroup_span_powers}, \path{R0416}, \path{thm_semigroup_span_powers}, \path{thm_char_zero_classification}, \path{thm_signed_example}, \path{thm_char_p_classification}, \path{thm_signed_four}, \path{thm_signed_lower}, in \path{B0166/Statements/Main.lean}, \path{B0166/Main.lean}, \path{B0166/Verify.lean}, \path{P0056/Theorems.lean}
\item[\cref{cor:finitetests}] \path{cor_finite_tests}, \path{SpanPowersNonzeroFinite}, \path{SpanPowersNonzeroFiniteNilpotent}, \path{spanPowersNonzero_iff_finite}, \path{spanPowersNonzero_iff_finiteNilpotent}, \path{thm_char_p_classification}, \path{span_contractedOf_finset}, \path{signedExample_of_not_isPrimePow}, \path{spanPowersNonzero_iff_charZero}, \path{signedSum_mem_span}, \path{CharP.exists'}, in \path{P0056/Semigroup.lean}, \path{P0056/Theorems.lean}, \path{B0166/Contracted/Frobenius.lean}, \path{B0166/Semigroup/SignedLetters.lean}, \path{B0166/Semigroup/Classification.lean}, \path{Mathlib/Algebra/CharP/Defs.lean}
\item[\cref{cor:sharp}] \path{cor_sharp}, \path{sharpPowerBound}, \path{nonzeroChainEquiv}, \path{chain_finrank}, \path{chainGenerator}, \path{chainGenerator_linearIndependent}, \path{chain_power_sum}, \path{chain_power_ne_zero}, \path{chainSpan_nonzeroPowers}, \path{ChainSemigroup}, \path{ChainSemigroup.mul}, \path{ChainSemigroup.mul_assoc'}, \path{ChainSemigroup.mul_comm'}, \path{ChainSemigroup.len}, \path{ChainSemigroup.len_mul}, \path{ChainSemigroup.len_le}, \path{ChainSemigroup.productsVanish}, \path{ChainSemigroup.mk_mul_mk_other}, \path{ChainSemigroup.mk_zero_mul}, \path{contractedProduct_commAssoc}, \path{contracted_productsVanish}, \path{contracted_finrank}, \path{transportProduct}, \path{transport_commAssoc}, \path{transport_productsVanish}, \path{transport_nonzeroPowers}, \path{Module.finrank_fin_fun}, in \path{P0056/Dimension.lean}, \path{B0166/Examples/SharpBound.lean}, \path{B0166/Examples/Chains.lean}, \path{B0166/Contracted/Basic.lean}, \path{B0166/Product/Constructions.lean}, \path{Mathlib/LinearAlgebra/Dimension/Constructions.lean}
\item[\cref{cor:rootsharp}] \path{cor_root_sharp}, \path{chainLevel_linearIndependent}, \path{chainGenerator}, \path{chain_power_sum}, \path{chain_power_ne_zero}, \path{chain_finrank}, \path{transportProduct}, \path{transport_commAssoc}, \path{transport_productsVanish}, \path{transport_power}, in \path{P0056/Corollaries.lean}, \path{B0166/Examples/SharpBound.lean}, \path{B0166/Product/Constructions.lean}
\item[\cref{def:cone}] \path{homogeneousFunctions}, \path{IsHomogeneousMap}, \path{IsCone}, in \path{B0166/Cone/Functions.lean}
\item[\cref{lem:dependence}] \path{zeroSet}, \path{restrictPoly}, \path{restrictPoly_apply}, \path{restrictPoly_mul}, \path{homogeneousComponent_mul_homogeneous}, \path{exists_power_decomposition}, \path{monomialProduct}, \path{productWeight}, \path{spanStep}, \path{spanStep_mono}, \path{monomialProduct_mul}, \path{productWeight_add_single}, \path{spanStep_mul}, \path{prod_X_pow_eq_monomial}, \path{totalDegree_prod_le}, \path{totalDegree_prod_X_pow}, \path{restrict_mem_spanStep}, \path{spanStepGenerators}, \path{spanStep_le_generators}, \path{finrank_generators_le}, \path{eval_sum_monomial}, \path{coeff_sum_monomial}, \path{exists_polynomial_relation}, \path{MvPolynomial.vanishingIdeal_zeroLocus_eq_radical}, in \path{B0166/Cone/Count.lean}, \path{B0166/Cone/Relation.lean}, \path{B0166/Cone/Dependence.lean}, \path{Mathlib/RingTheory/Nullstellensatz.lean}
\item[\cref{lem:powertest}] \path{finrank_le_of_power_map}, \path{wordProductOf}, \path{consEquivFun}, \path{sum_fun_succ}, \path{power_sum_expansion}, \path{isHomogeneous_wordMonomial}, \path{le_of_forms_trivial_zero}, \path{MvPolynomial.funext}, in \path{B0166/Cone/PowerMaps.lean}, \path{B0166/Cone/Dependence.lean}, \path{Mathlib/Algebra/MvPolynomial/Funext.lean}
\item[\cref{lem:comparison}] \path{quotientCoordinates}, \path{quotientCoordinates_eq_zero}, \path{quotientCoordinates_surjective}, \path{finrank_add_le_of_cone}, \path{exists_spanning_good}, \path{exists_maximum_avoiding}, \path{prod_mem_homogeneousFunctions}, \path{dual_mem_homogeneousFunctions}, \path{comp_mem_homogeneousFunctions}, \path{exists_polynomial_of_mem}, \path{power_mem_homogeneousFunctions}, \path{isHomogeneousMap_power}, \path{IsHomogeneousMap.comp_linear}, \path{IsHomogeneousMap.linear_comp}, \path{IsHomogeneousMap.add}, \path{IsHomogeneousMap.apply_smul}, \path{isCone_preimage}, \path{IsCone.prod}, \path{homogeneousFunctions_smul}, \path{IsCone.smul_mem}, \path{isHomogeneousMap_zero}, \path{isHomogeneousMap_linear}, \path{MvPolynomial.funext}, in \path{B0166/Cone/Avoiding.lean}, \path{B0166/Cone/Functions.lean}, \path{Mathlib/Algebra/MvPolynomial/Funext.lean}
\item[\cref{prop:multipliers}] \path{IsZariskiOpen}, \path{multiplierSet}, \path{productSpan}, \path{basisVec_zero}, \path{good_iff}, \path{genericMultipliers}, \path{basisVec}, \path{basisVec_eq}, \path{basisVec_mem}, \path{basisVec_equivFun}, \path{basisVec_eq_zero}, \path{basisVec_smul}, \path{basisWord}, \path{mixedSpace}, \path{mixed_expansion}, \path{mixed_mem}, \path{mixedProjection}, \path{mixedProjection_apply}, \path{mixedCoord}, \path{mixedCoord_eq_zero}, \path{mixedGamma}, \path{mixedCoord_expansion}, \path{outerForm}, \path{outerForm_eval}, \path{isHomogeneous_wordMonomial_ring}, \path{outerForm_homogeneous}, \path{jointForm}, \path{jointForm_eval}, \path{jointForm_homogeneous}, \path{diagonal_certificate}, \path{MonomialIndex}, \path{ColIndex}, \path{mem_degreeMonomials}, \path{degree_of_coeff_ne_zero}, \path{homogeneous_eq_sum}, \path{exists_monomial_combination}, \path{isHomogeneous_map_eval}, \path{forms_open}, \path{power_mem_span_words}, \path{finrank_le_of_power_map_submodule}, \path{power_add_assoc}, \path{power_smul}, \path{MvPolynomial.funext}, in \path{B0166/Multipliers/Main.lean}, \path{B0166/Multipliers/Forms.lean}, \path{B0166/Multipliers/Diagonal.lean}, \path{B0166/Multipliers/Open.lean}, \path{B0166/Cone/PowerMaps.lean}, \path{B0166/Cone/ShortLength.lean}, \path{B0166/Product/Power.lean}, \path{Mathlib/Algebra/MvPolynomial/Funext.lean}
\item[\cref{lem:lifting}] \path{lineFamily}, \path{exists_pivot}, \path{pivotMatrix}, \path{le_rank_of_det}, \path{finite_rank_lt}, \path{exists_lift}, in \path{B0166/Rank/Line.lean}
\item[\cref{lem:mixed}] \path{socleMap}, \path{socleMap_eq_zero_iff}, \path{isLineFamily_socleMap}, \path{exists_curve}, \path{coeff_one_line_curve}, \path{isSoc_one}, \path{isSoc_mixed}, \path{mulMap}, \path{IsSoc}, \path{isSoc_toUnitization_iff}, \path{IsSoc.mul_right}, \path{IsSoc.mul_left}, \path{IsSoc.add}, \path{IsSoc.sub}, \path{IsSoc.of_natCast_mul}, \path{isLineFamily_mulMap}, \path{coeff_one_mul}, \path{coeff_one_pow}, \path{eq_zero_of_eval_eq_zero}, \path{isSoc_coeff}, in \path{B0166/Socle/MixedProducts.lean}, \path{B0166/Socle/Multiplication.lean}
\item[\cref{lem:translation}] \path{powerMap}, \path{genericSet}, \path{lineOpen_genericSet}, \path{genericSet_nonempty_of_infinite}, \path{IsSoc.sum}, \path{isSoc_power_mul}, \path{mul_power_eq_zero}, \path{power_translate_kernel}, \path{power_translate_socle}, \path{isSoc_power_socle}, \path{translate_power_mul}, \path{isSoc_translate}, \path{isLineFamily_mulMap}, \path{toUnitization_pow}, in \path{B0166/PowerSubspace/Rank.lean}, \path{P0056/Corollaries.lean}, \path{B0166/Socle/Translation.lean}, \path{B0166/Socle/Multiplication.lean}, \path{B0166/Product/Ring.lean}
\item[\cref{lem:ranks}] \path{kernelLayer}, \path{finrank_range_succ}, \path{range_succ_le}, \path{socle_rank_formula}, \path{layer_finrank_eq}, \path{layer_ker_eq}, \path{socleRank_formula}, in \path{B0166/Rank/Layers.lean}, \path{P0056/Corollaries.lean}, \path{B0166/PowerSubspace/Rank.lean}
\item[\cref{prop:cost}] \path{rank_le_socleRank}, \path{finrank_le_socleRank}, \path{socleRank}, \path{socleKernel}, \path{powerRange}, \path{genericSet}, \path{mem_socleKernel}, \path{powerRange_le}, \path{quotientProduct}, \path{quotient_commAssoc}, \path{quotient_power}, in \path{B0166/PowerSubspace/Rank.lean}, \path{B0166/Product/Constructions.lean}
\item[\cref{prop:estimates}] \path{powerKernel}, \path{powerKernel_ideal}, \path{quotientMul}, \path{quotientMul_commAssoc}, \path{quotientMul_power}, \path{powerLift}, \path{powerLift_injective}, \path{range_powerLift}, \path{finrank_quotient_powerKernel}, \path{socleIdeal}, \path{quotientMul_eq_zero_of_mem}, \path{quotientMul_eq_zero_of_mem_left}, \path{finrank_socleIdeal}, \path{isCone_powerZero}, \path{finrank_le_layer_kernel}, \path{finrank_le_layer_socle}, \path{powerFamily}, \path{exists_section}, \path{finrank_add_le_sup}, \path{quotientProduct}, \path{quotient_commAssoc}, \path{quotient_power}, \path{exists_maximum_avoiding}, \path{finrank_add_le_of_cone}, in \path{B0166/PowerSubspace/Quotient.lean}, \path{B0166/PowerSubspace/Estimates.lean}, \path{B0166/Rank/Layers.lean}, \path{B0166/Product/Constructions.lean}, \path{B0166/Cone/Avoiding.lean}
\item[\cref{prop:induction}] \path{corePowerBound}, \path{power_subspace_core}, \path{finrank_powerRange_lt}, \path{mulMap_pow_eq_foldr}, \path{genericSet_nonempty}, \path{layers_le}, \path{kernelLayer_succ_le}, \path{finrank_eq_range_add_sum}, \path{exists_spanning_good}, \path{exists_maximum_avoiding}, \path{finrank_add_le_of_cone}, \path{foldr_eq_zero_of_productsVanish}, \path{quotientProduct}, \path{quotient_commAssoc}, \path{quotient_power}, \path{quotient_productsVanish}, in \path{B0166/PowerSubspace/Theorem.lean}, \path{B0166/PowerSubspace/Rank.lean}, \path{B0166/Rank/Layers.lean}, \path{B0166/Cone/Avoiding.lean}, \path{B0166/Product/Power.lean}, \path{B0166/Product/Constructions.lean}
\item[\cref{lem:spanbound}] \path{frobeniusSpanBound}, \path{natCast_ne_zero_of_lt}, \path{frobenius_span_bound_closed}, \path{exists_power_eq_of_mem}, \path{power_linearCombination}, \path{powerSpan_mul_mem}, \path{powerSpan_eq_span_basis}, \path{powerSpan_one}, \path{frobenius_span_closed}, \path{extendMap}, \path{extendProduct}, \path{extendMap_apply}, \path{extendMap_basis}, \path{extendProduct_apply}, \path{bilinear_expand}, \path{extendMap_mul}, \path{extendMap_power}, \path{extendProduct_basis}, \path{extendProduct_commAssoc}, \path{foldrValuesProduct}, \path{span_extendMap}, \path{foldr_mem_span_extend}, \path{extendProduct_nilpotent}, \path{finrank_span_extendMap}, \path{corePowerBound}, \path{restrictProduct}, \path{restrict_power}, \path{restrict_commAssoc}, \path{restrict_productsVanish}, \path{power_mul}, in \path{B0166/Frobenius/Main.lean}, \path{B0166/Frobenius/Span.lean}, \path{B0166/Frobenius/Closed.lean}, \path{B0166/Frobenius/BaseChange.lean}, \path{B0166/PowerSubspace/Theorem.lean}, \path{B0166/Product/Constructions.lean}, \path{B0166/Product/Ring.lean}
\item[\cref{cor:fieldobstruction}] \path{cor_scalar_powers}, \path{missingRootPlane}, in \path{P0056/Dimension.lean}, \path{B0166/Examples/MissingRoot.lean}
\item[\cref{cor:powerkernel}] \path{cor_power_kernel}, \path{power_add_char}, \path{power_smul}, \path{power_zero_vector}, \path{perfectFieldCriterion}, in \path{P0056/Corollaries.lean}, \path{B0166/Product/Ring.lean}, \path{B0166/Product/Power.lean}, \path{B0166/Frobenius/Main.lean}
\item[\cref{def:contracted}] \path{ContractedSemigroupAlgebra}, \path{semigroupPower}, \path{InjectivePowers}, \path{contractedOf}, \path{contractedMul}, \path{contractedPow}, \path{signedSum}, \path{SpanPowersNonzero}, \path{SignedZeroPowerExample}, in \path{B0166/Statements/Main.lean}
\item[\cref{lem:frobletters}] \path{frobenius_contracted_ne_zero}, \path{spanPowersNonzero_char}, \path{power_sum_char}, \path{contracted_coeff_sum}, \path{span_contractedOf_finset}, \path{exists_nonzero_letter}, \path{power_add_char}, \path{power_smul}, \path{contractedProduct_commAssoc}, \path{contractedOf_power}, in \path{B0166/Contracted/Frobenius.lean}, \path{B0166/Product/Ring.lean}, \path{B0166/Product/Power.lean}, \path{B0166/Contracted/Basic.lean}
\item[\cref{prop:residue}] \path{spanPowersNonzero_charZero}, \path{exists_valuationSubring_prime}, \path{residue_charP}, \path{spanPowersNonzero_one_charZero}, \path{frobenius_contracted_ne_zero}, \path{span_contractedOf_finset}, \path{exists_nonzero_letter}, \path{mapContracted_of}, \path{mapContracted_smul}, \path{mapContracted_sum}, \path{mapContracted_zero}, \path{mapContracted_power}, \path{mapContracted_injective}, \path{power_smul}, \path{Ideal.image_subset_nonunits_valuationSubring}, \path{CharP.charP_iff_prime_eq_zero}, in \path{B0166/Contracted/CharZero.lean}, \path{B0166/Semigroup/Classification.lean}, \path{B0166/Contracted/Frobenius.lean}, \path{B0166/Contracted/Basic.lean}, \path{B0166/Product/Power.lean}, \path{Mathlib/RingTheory/Valuation/LocalSubring.lean}, \path{Mathlib/Algebra/CharP/Basic.lean}
\item[\cref{lem:words}] \path{wordDegree}, \path{wordDegree_add}, \path{WordSemigroup}, \path{WordSemigroup.classOf}, \path{WordSemigroup.mul}, \path{WordSemigroup.classOf_mul}, \path{WordSemigroup.mul_assoc'}, \path{WordSemigroup.mul_comm''}, \path{WordSemigroup.len}, \path{WordSemigroup.len_mul}, \path{WordSemigroup.len_le}, \path{WordSemigroup.len_foldr}, \path{WordSemigroup.productsVanish}, \path{WordSemigroup.code_injective}, \path{WordSemigroup.letter}, \path{WordSemigroup.letter_injective}, \path{WordSemigroup.letter_ne_zero}, \path{WordSemigroup.semigroupPower_letter}, \path{WordSemigroup.wordUnit_letter_pow}, \path{WordSemigroup.wordUnit_prod_pow}, \path{WordSemigroup.power_letters}, \path{WordSemigroup.classIndex}, \path{WordSemigroup.classIndex_eq}, \path{WordSemigroup.classIndex_none}, \path{WordSemigroup.power_letters_classes}, \path{WordSemigroup.semigroupPower_letter_top}, \path{WordSemigroup.injectivePowers_letters}, \path{WordSemigroup.sum_letters_image}, \path{WordSemigroup.letters_sum_ne_zero}, \path{WordSemigroup.contractedPow_letters_zero}, \path{WordSemigroup.signedZeroPowerExample_of_classes}, \path{contracted_coeff_sum}, \path{toUnitization}, \path{toUnitization_add}, \path{toUnitization_mul}, \path{toUnitization_pow}, \path{toUnitization_injective}, \path{contractedProduct_commAssoc}, \path{contractedOf_power}, \path{Finset.sum_pow_eq_sum_piAntidiag}, \path{Nat.multinomial_spec}, in \path{B0166/Semigroup/Words.lean}, \path{B0166/Semigroup/Expansion.lean}, \path{B0166/Semigroup/Example.lean}, \path{B0166/Contracted/Frobenius.lean}, \path{B0166/Product/Ring.lean}, \path{B0166/Contracted/Basic.lean}, \path{Mathlib/Data/Nat/Choose/Multinomial.lean}
\item[\cref{lem:alternating}] \path{exists_alternating_binomial}, \path{alternating_downward}, \path{exists_step}, \path{gcd_half_choose}, \path{suffixGcd}, \path{suffixGcd_succ}, \path{suffixGcd_self}, \path{suffixGcd_dvd}, \path{Choose.gcd_choose_eq_one_of_not_isPrimePow}, \path{Choose.eq_pow_multiplicity_of_choose_modEq_zero_nat}, \path{Nat.choose_succ_right_eq}, in \path{B0166/Semigroup/AlternatingBinomial.lean}, \path{Mathlib/Data/Nat/Choose/Lucas.lean}, \path{Mathlib/Data/Nat/Choose/Basic.lean}
\item[\cref{cor:signedminimum}] \path{cor_signed_minimum}, \path{thm_signed_four}, \path{thm_signed_lower}, \path{R0416}, in \path{P0056/Semigroup.lean}, \path{P0056/Theorems.lean}, \path{B0166/Verify.lean}
\end{itemize}
\end{small}

\end{document}